\documentclass[leqno]{article}
\usepackage[french,english]{babel}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsfonts}
\usepackage{enumerate}
\usepackage{vmargin}
\usepackage[all]{xy}
\usepackage{mathrsfs}
\usepackage{mathtools}
\usepackage{lmodern}
\usepackage{slashed}
\usepackage[colorlinks=true,linkcolor=blue,pagebackref=true,hyperfootnotes=false]{hyperref}
\hypersetup{pdftitle={Quantitative similarities for amenable algebras of two-by-two matrix-valued functions},pdfauthor={Cedric Arhancet}}
\setmarginsrb{3cm}{3cm}{3.5cm}{3cm}{0cm}{0cm}{1.5cm}{3cm}
\usepackage{comment}
\usepackage{accents}
\newlength{\dhatheight}

\newcommand{\Cbb}{\ensuremath{\mathbb{C}}}
\newcommand{\C}{\mathrm{C}}

\newcommand{\N}{\ensuremath{\mathbb{N}}}
\newcommand{\B}{\mathrm{B}}

\newcommand{\I}{\mathrm{I}}

\newcommand{\M}{\mathrm{M}}

\newcommand{\diag}{\mathrm{diag}}

\newcommand{\dist}{\mathrm{dist}} %distance

\newcommand{\R}{\ensuremath{\mathbb{R}}}

\newcommand{\Id}{\mathrm{Id}}

\renewcommand{\leq}{\ensuremath{\leqslant}}
\renewcommand{\geq}{\ensuremath{\geqslant}}
\newcommand{\qed}{\hfill \vrule height6pt  width6pt depth0pt}
\newcommand{\bnorm}[1]{ \big\| #1  \big\|}
\newcommand{\Bnorm}[1]{ \Big\| #1  \Big\|}

\newcommand{\norm}[1]{\left\Vert#1\right\Vert}

\newcommand{\co}{\colon}

\newcommand{\ot}{\otimes}

\newcommand{\cb}{\mathrm{cb}}

\let\i\relax
\newcommand{\i}{\mathrm{i}}

\newcommand{\ov}{\overset}
\newcommand{\sa}{\mathrm{sa}}

\newcommand{\epsi}{\varepsilon}

\DeclareMathOperator{\Tr}{Tr}

\DeclareMathOperator{\Ran}{Ran}

\newtheorem{thm}{Theorem}[section]

\newtheorem{prop}[thm]{Proposition}

\newtheorem{lemma}[thm]{Lemma}

\newtheorem{remark}[thm]{Remark}
\newtheorem{example}[thm]{Example}

\newenvironment{proof}[1][]{\noindent {\it Proof #1} : }{\hbox{~}\qed
\smallskip
}
\usepackage{tocloft}
\numberwithin{equation}{section}
\usepackage[nottoc,notlot,notlof]{tocbibind}
\let\OLDthebibliography\thebibliography
\renewcommand\thebibliography[1]{
  \OLDthebibliography{#1}
  \setlength{\parskip}{0pt}
  \setlength{\itemsep}{0pt plus 0.3ex}
}
\begin{document}
\selectlanguage{english}
\title{\bfseries{Quantitative similarities for amenable algebras of two-by-two matrix-valued functions}}
\date{}
\author{\bfseries{C\'edric Arhancet}}
\maketitle
\begin{abstract}
We study norm-closed subalgebras $A$ of $\C(X,\M_2)$ containing the scalar functions, where $X$ is a compact metrizable space. We characterize amenability of $A$ by semisimplicity of its fibres and a uniform bound on the norms of the elements $2p-\I_2$ associated with their primitive idempotents. This bound is the exact similarity constant in the faithful representation given by the direct sum of all evaluations. In particular, an amenable algebra of this form admits a similarity to a nuclear $\C^*$-algebra with cost at most $\sqrt{2\operatorname{AM}(A)-1}$. The estimate is sharp already for a two-dimensional algebra in $\M_2$. The similarity is constructed from positive matrix-valued functions which are continuous away from the scalar fibres. Although these functions need not be continuous everywhere, the induced algebra isomorphism preserves continuous sections. We also prove the corresponding results for locally trivial bundles of $\M_2$-algebras, and give a noncommutative example for which no continuous matrix-valued similarity is available. We prove a central saturation inequality and a finite-orbit descent result. For fields with only scalar and two-dimensional fibres, the transported adjoint and similarity preserve H\"older regularity with bounds independent of the spectral gap. An explicit smooth section shows that differentiability need not be preserved by any selfadjointizing similarity.
\end{abstract}
\makeatletter
\renewcommand{\@makefntext}[1]{#1}
\makeatother
{\hypersetup{linkcolor=blue}\tableofcontents}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Introduction}
\label{sec:Introduction}
The amenability of a Banach algebra is defined without reference to an involution. Nevertheless, for $\C^*$-algebras, it is equivalent to nuclearity by the work of Connes and Haagerup; see \cite[Section 7.4]{BLM04} and \cite{Haa83}. This leads to the question of whether an amenable operator algebra must be isomorphic, as a Banach algebra, to a nuclear $\C^*$-algebra. Here an operator algebra is a norm-closed, not necessarily selfadjoint, subalgebra of $\B(H)$ for a complex Hilbert space $H$.

Choi, Farah and Ozawa constructed a nonseparable amenable subalgebra of $\ell^\infty(\N,\M_2)$ which is not isomorphic to a $\C^*$-algebra \cite[Theorem 1]{CFO14}. Their construction also shows that local similarities with uniformly bounded costs do not, by themselves, provide a global similarity. The question restricted to separable operator algebras is not settled by that example. Positive results are known for several classes. In particular, Gifford treated algebras of compact operators using the total reduction property \cite{Gif06}, Choi proved an internal similarity theorem for commutative operator amenable subalgebras of finite von Neumann algebras \cite[Theorem 1.1]{Cho13}, and Marcoux and Popov proved that every commutative amenable operator algebra is similar to a $\C^*$-algebra \cite[Theorem 2.10]{MP16}. Clou\^atre and Marcoux obtained a similarity theorem for weak* closed residually finite-dimensional operator algebras with the total reduction property \cite[Theorem 4.5]{CM19}. The weak* closedness assumption in that result cannot simply be replaced by norm closedness.

In this paper, we consider a different locality assumption. Let $X$ be a nonempty compact metrizable space and let $A$ be a norm-closed algebra satisfying
\begin{equation}
\label{eq:central-inclusion}
\C(X)\I_2 
\subset A 
\subset \C(X,\M_2).
\end{equation}
For any $x \in X$, we denote its evaluation algebra by $A_x \ov{\mathrm{def}}{=} \{a(x):a \in A\}$. The inclusion of the scalar functions makes $A$ a $\C(X)$-module. Consequently, membership in $A$ can be checked fibrewise, provided that the section under consideration is continuous. This last qualification is essential: a bounded field of similarities need not preserve continuous sections.

We describe the invariant which occurs in our result. Suppose that each $A_x$ is semisimple. A unital semisimple subalgebra of $\M_2$ is either $\Cbb \I_2$, $\M_2$, or a two-dimensional algebra of the form $\Cbb p_x + \Cbb(\I_2-p_x)$, where $p_x$ is a rank-one idempotent. Put
\begin{equation}
\label{eq:definition-K}
\mathrm{K}(A) 
\ov{\mathrm{def}}{=} \sup\bigl(\{1\}\cup\{\norm{2p_x-\I_2}: x \in X,\ \dim A_x = 2\}\bigr).
\end{equation}
The value in \eqref{eq:definition-K} is unchanged if $p_x$ is replaced by $\I_2-p_x$.

We use a specified faithful representation when discussing the optimal cost of a spatial similarity. Set $H_X \ov{\mathrm{def}}{=} \ell^2_X \ot \Cbb^2$ and let $\pi_X(a) \ov{\mathrm{def}}{=} \bigoplus_{x \in X}a(x)$. We define
\begin{equation}
\label{eq:atomic-cost}
s_X(A) 
\ov{\mathrm{def}}{=} \inf\bigl\{\norm{S}\norm{S^{-1}}: S \in \B(H_X)\text{ invertible}, S\pi_X(A)S^{-1}\text{ selfadjoint}\bigr\},
\end{equation}
with infimum $+\infty$ when there is no such operator. The use of all evaluations in this definition removes any possible dependence on a measure on $X$.

\begin{thm}
\label{thm:main}
Let $X$ be a nonempty compact metrizable space and let $A$ satisfy \eqref{eq:central-inclusion}. Then the following conditions are equivalent:
\begin{enumerate}
\item $A$ is amenable as a Banach algebra.
\item Every algebra $A_x$ is semisimple and $\mathrm{K}(A) < \infty$.
\end{enumerate}
If these conditions hold and $K \ov{\mathrm{def}}{=} \mathrm{K}(A)$, there exists a bounded Borel function $h \co X \to \M_2$ such that
\begin{equation}
\label{eq:main-metric}
\det h(x) = 1, \quad K^{-1}\I_2 \leq h(x) \leq K\I_2 \quad\text{for any }x \in X,
\end{equation}
and the map
\begin{equation}
\label{eq:main-isomorphism}
\Theta \co A \to \C(X,\M_2), \quad a \mapsto h^{\frac{1}{2}}ah^{-\frac{1}{2}},
\end{equation}
is a $\C(X)$-linear algebra isomorphism onto a nuclear $\C^*$-subalgebra. Moreover, $h$ is continuous outside the closed set $\{x:A_x = \Cbb \I_2\}$, and
\begin{equation}
\label{eq:main-costs}
s_X(A) = K, \quad
\norm{\Theta}_{\cb} \leq K, \quad
\norm{\Theta^{-1}}_{\cb} \leq K.
\end{equation}
Finally,
\begin{equation}
\label{eq:main-AM}
\frac{1+K^2}{2} \leq \operatorname{AM}(A) \leq K^2.
\end{equation}
\end{thm}
In particular, Theorem~\ref{thm:main} gives the estimate
\begin{equation}
\label{eq:AM-sharp-cost}
s_X(A) \leq \sqrt{2\operatorname{AM}(A)-1}.
\end{equation}
For any prescribed $K \geq 1$, a two-dimensional algebra in $\M_2$ attains equality in \eqref{eq:AM-sharp-cost}; see Example~\ref{ex:sharp}. Thus this estimate cannot be improved as a function of the amenability constant alone in the class \eqref{eq:central-inclusion}. We do not claim that the upper bound in \eqref{eq:main-AM} is an equality in general.

The locality assumption \eqref{eq:central-inclusion} is part of the theorem. We do not remove it, and the result does not address arbitrary separable amenable subalgebras of $\C(X,\M_2)$. Also, the similarity in \eqref{eq:main-costs} is taken in $\B(H_X)$, not in $\C(X,\M_2)$. Example~\ref{ex:no-continuous} shows that this distinction is necessary, even for a noncommutative algebra in the class considered here.

\paragraph{Approach of the paper}
The two-dimensional fibres have an intrinsic pair of primitive idempotents, up to permutation. We first compute both their amenability constants and their optimal similarity constants. For such a pair $p,q$, the matrix $p^*p+q^*q$ defines a compatible positive metric. A trace normalization places these metrics in a fixed convex ball of selfadjoint matrices. We extend the normalized metrics through the full matrix fibres using Dugundji's theorem \cite[Theorem 4.1]{Dug51}, and then normalize the determinant. At a scalar fibre, a continuous section is asymptotically scalar. This makes the discontinuity of the metric harmless for conjugation. A partition of unity then gives an adjoint in the original algebra, rather than merely in an ambient algebra of bounded functions.

\paragraph{Structure of the paper}
Section~\ref{sec:preliminaries} records the localization and amenability facts used below. Section~\ref{sec:two-dimensional} contains the two-dimensional computations. We prove Theorem~\ref{thm:main} in Section~\ref{sec:gluing}. Section~\ref{sec:bundles} extends the result to locally trivial bundles of $\M_2$-algebras. Section~\ref{sec:examples} gives examples and describes the distinction between continuous metrics and continuous transported adjoints. Sections~\ref{sec:partial-localization} and \ref{sec:regularity-collapse} contain the additional localization and regularity results. %Section~\ref{sec:questions} develops questions on higher matrix size, continuous metrics, sharp amenability constants, perturbations and topology.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Preliminaries and localization}
\label{sec:preliminaries}
We write $\M_d$ for $\M_d(\Cbb)$ with its operator norm. The symbol $\Tr$ denotes the unnormalized trace. An idempotent is an element $p$ satisfying $p^2 = p$. The word projection is reserved for a selfadjoint idempotent. All algebras in the main results are unital, with the same identity as their ambient algebra. We denote by $A^\dagger \ov{\mathrm{def}}{=} \{a^*:a \in A\}$ the adjoint algebra, reserving $A^*$ for the Banach dual when both notions occur.

For a unital Banach algebra $A$, let $A\widehat\otimes_\pi A$ denote its Banach-space projective tensor product. We use the actions $a\cdot(x\ot y) = ax\ot y$ and $(x\ot y)\cdot a = x\ot ya$, and the multiplication map $\mu(x\ot y) = xy$. A bounded approximate diagonal is a bounded net $(m_\alpha)$ such that
\begin{equation}
\label{eq:approximate-diagonal}
a\cdot m_\alpha-m_\alpha\cdot a \to 0, \quad \mu(m_\alpha) \to 1
\quad\text{for any }a \in A.
\end{equation}
By Johnson's characterization, $A$ is amenable if and only if it has a bounded approximate diagonal \cite{Joh72}; see also \cite[Theorem 2.2.4 pp.~45--46]{Run02}. The amenability constant $\operatorname{AM}(A)$ is the infimum of the bounds of such nets. We set $\operatorname{AM}(A) = +\infty$ when $A$ is not amenable.

% Optional consolidation fragment, v06, 22 November 2026.
% Extracted from the last paragraph of SIM.v03.T1, not a new research target.
% Foundations: Goldstine and the Hahn--Banach convex-closure principle.
% This translation awaits v06 P/A and the applicable source audit.

\begin{lemma}
\label{lem:virtual-diagonal-bound}
Let $E$ be a unital Banach algebra, and suppose that
$M\in(E\widehat\otimes_\pi E)^{**}$ satisfies
\[
a\cdot M=M\cdot a\quad(a\in E),\qquad
\mu^{**}(M)=1_E.
\]
Then $E$ has an approximate diagonal bounded by $\norm{M}$. In
particular, $\operatorname{AM}(E)\leq\norm{M}$.
\end{lemma}

% dep-owner: SIM.v06.lem:virtual-diagonal-bound
\begin{proof}
Put $c=\norm{M}$. Goldstine's theorem \cite[Theorem 2.6.26 p.~232]{Meg98} supplies a net
$(n_\beta)$ in $E\widehat\otimes_\pi E$, bounded by $c$, converging
weak* to $M$. Fix $a_1,\ldots,a_s\in E$. In the finite product
\[
\left(E\widehat\otimes_\pi E\right)^s\times E,
\]
the tuples
\[
\bigl(a_1\cdot n_\beta-n_\beta\cdot a_1,\ldots,
      a_s\cdot n_\beta-n_\beta\cdot a_s,
      \mu(n_\beta)-1_E\bigr)
\]
converge weakly to zero, by the two assumed identities. The weak
closure of a convex subset of a Banach space equals its norm closure,
by Hahn--Banach separation, equivalently \cite[Theorem 2.5.16 p.~216]{Meg98}. Hence, for every $\epsi>0$, a
finite convex combination of these tuples has norm less than
$\epsi$. Take the same convex combination of the tensors
$n_\beta$. Its norm is at most $c$, each of its displayed module
defects has norm less than $\epsi$, and its product is within
$\epsi$ of $1_E$. Directing these choices by finite subsets of
$E$ and positive tolerances gives the required approximate diagonal.
\end{proof}

\begin{lemma}
\label{lem:amenability-transport}
Let $A$ and $B$ be unital Banach algebras.
\begin{enumerate}
\item If $q \co A \to B$ is a contractive surjective homomorphism, then $\operatorname{AM}(B) \leq \operatorname{AM}(A)$.
\item If $\theta \co B \to A$ is a bounded algebra isomorphism and $B$ is a nuclear $\C^*$-algebra, then $\operatorname{AM}(A) \leq \norm{\theta}^2$.
\end{enumerate}
\end{lemma}
% dep-owner: SIM.lem:amenability-transport
\begin{proof}
1. Apply $q\ot q$ to an approximate diagonal of $A$. For $b = q(a)$, its centrality defect is the image of $a\cdot m_\alpha-m_\alpha\cdot a$, and its product converges to $1_B$. The norm of $q\ot q$ is at most $1$.

2. A nuclear $\C^*$-algebra has approximate diagonals with bounds arbitrarily close to $1$, by Haagerup's norm-one virtual diagonal theorem \cite[Theorem 3.1 p.~311]{Haa83} and Lemma~\ref{lem:virtual-diagonal-bound}; see also \cite[Section 7.4.17]{BLM04}. Apply $\theta\ot\theta$ to such a net. For any $a \in A$, use $b = \theta^{-1}(a)$ in the centrality relation. Its norm is bounded by $\norm{\theta}^2$ times the original bound. This proves the assertion.
\end{proof}

\begin{lemma}
\label{lem:localization}
Let $X$ be a compact metric space, let $V$ be a finite-dimensional normed space, and let $Y$ be a closed $\C(X)$-submodule of $\C(X,V)$. For any $x \in X$, set $Y_x \ov{\mathrm{def}}{=} \{y(x):y \in Y\}$. For any $b \in \C(X,V)$, we have
\begin{equation}
\label{eq:localization-distance}
\operatorname{dist}(b,Y) = \sup_{x \in X}\operatorname{dist}(b(x),Y_x).
\end{equation}
Consequently, a continuous function $b$ belongs to $Y$ if and only if $b(x) \in Y_x$ for any $x \in X$.
\end{lemma}
% dep-owner: SIM.lem:localization
\begin{proof}
Every evaluation is contractive, which gives one inequality. Put $d \ov{\mathrm{def}}{=} \sup_x\operatorname{dist}(b(x),Y_x)$ and fix $\epsi > 0$. For any $x \in X$, choose $y_x \in Y$ with $\norm{b(x)-y_x(x)} < d+\epsi$. This estimate remains valid on an open neighbourhood $U_x$ of $x$. Choose a finite subcover $U_{x_1},\ldots,U_{x_N}$. Put $t_i(z) = \dist(z,X\setminus U_{x_i})$, taking $t_i=1$ when $U_{x_i}=X$, and set $\varphi_i = \frac{t_i}{\sum_jt_j}$. These functions are continuous, nonnegative and sum to one. The denominator is positive because the open sets cover $X$, and $\varphi_i(z)>0$ implies $z\in U_{x_i}$. The function $y = \sum_i\varphi_i y_{x_i}$ belongs to $Y$, and
\begin{equation*}
\norm{b(z)-y(z)} \leq \sum_i\varphi_i(z)\norm{b(z)-y_{x_i}(z)} \leq d+\epsi \quad(z \in X).
\end{equation*}
Taking the supremum over $z$ and then letting $\epsi \to 0$ proves \eqref{eq:localization-distance}. The last assertion follows from the norm closedness of $Y$.
\end{proof}

\begin{remark}\normalfont
\label{rem:bundle-localization}
The proof of Lemma~\ref{lem:localization} also applies to continuous sections of a finite-dimensional normed vector bundle: the norm of the difference of two sections is continuous, and scalar partitions of unity act on sections. We will use this formulation in Section~\ref{sec:bundles}.
\end{remark}

\begin{lemma}
\label{lem:subhomogeneous}
Let $D$ be a unital $\C^*$-subalgebra of $\C(X,\M_2)$ which contains $\C(X)\I_2$. Then every irreducible representation of $D$ has dimension at most $2$. In particular, $D$ is nuclear.
\end{lemma}
% dep-owner: SIM.lem:subhomogeneous
\begin{proof}
The central copy of $\C(X)$ acts by scalars in any unital irreducible representation $\rho$ of $D$. Thus there is $x \in X$ such that $\rho(f\I_2) = f(x)I$ for any $f \in \C(X)$. If $a(x) = 0$, cutoff functions vanishing near $x$ show that $a$ is a norm limit of elements $fa$ with $f(x) = 0$. Indeed, choose $f$ with $0 \leq f \leq 1$, equal to $1$ outside a neighbourhood on which $\norm{a(\cdot)}$ is small. Hence $\rho$ factors through the evaluation algebra $D_x$. This is a $\C^*$-subalgebra of $\M_2$, so its irreducible representations have dimension at most $2$. Finally, subhomogeneous $\C^*$-algebras are nuclear by \cite[Proposition 2.7.7 p.~57]{BO08}.
\end{proof}

% Consolidation fragment, v06, 22 November 2026.
% Source lineage: SIM.v03.D1 (specialized to C(X)) and SIM.v03.D4.
% This translation is a contribution awaiting the full v06 P/A review.
% Existing v03 reviews remain attached to their original frozen hashes.

\begin{lemma}
\label{lem:scalar-diagonal}
Let $X$ be a nonempty compact Hausdorff space. Then $\C(X)$ has a
contractive approximate diagonal whose product is the identity at every
stage. In particular, $\operatorname{AM}(\C(X))=1$.
\end{lemma}

% dep-owner: SIM.v06.lem:scalar-diagonal
\begin{proof}
For finitely many functions $v_1,\ldots,v_r\in\C(X)$ with
$|v_j(x)|=1$ and an integer $N\geq1$, put
\[
m_N=\frac{1}{N^r}
\sum_{0\leq k_1,\ldots,k_r<N}
\left(\prod_{j=1}^r v_j^{k_j}\right)
\ot\left(\prod_{j=1}^r v_j^{-k_j}\right).
\]
Every factor in this average has norm one. Hence
$\norm{m_N}_\pi\leq1$ and $\mu(m_N)=1$. For fixed $j$, rewrite
the right module action by increasing the $j$th exponent by one.
The terms with that exponent between $1$ and $N-1$ cancel with the
left module action. The two remaining faces each have $N^{r-1}$
terms of projective norm one, so
\[
\norm{v_j\cdot m_N-m_N\cdot v_j}_\pi\leq\frac{2}{N}.
\]
Every real-valued $b\in\C(X)$ of norm at most one is the real part
of the continuous unimodular function
\[
v=b+\i\sqrt{1-b^2},\qquad b=\frac{v+v^{-1}}{2}.
\]
Splitting an arbitrary function into its real and imaginary parts
therefore expresses it as a linear combination of finitely many
unimodular functions. Given a finite subset of $\C(X)$, use all
the functions in these decompositions in the displayed average.
The defect for each member of that finite subset tends to zero as
$N$ increases. Directing these choices by finite subsets and positive
tolerances gives the asserted approximate diagonal.
Finally, multiplication is contractive and $\norm{1}=1$, so the
products of any bounded approximate diagonal force its bound to be
at least one.
\end{proof}

\begin{lemma}
\label{lem:finite-sum-diagonal}
Let $E_1,\ldots,E_q$ be nonzero unital Banach algebras, where $q\geq1$,
and give $E=\bigoplus_{i=1}^q{}_{\infty}E_i$ its maximum norm. Then
\[
\operatorname{AM}(E)=\max_{1\leq i\leq q}\operatorname{AM}(E_i).
\]
\end{lemma}

% dep-owner: SIM.v03.D4
\begin{proof}
Write $j_i\co E_i\to E$ and $p_i\co E\to E_i$ for the coordinate
inclusion and projection. We first prove that, for
$z_i\in E_i\widehat\otimes_\pi E_i$,
\begin{equation}
\label{eq:diagonal-block-max}
\left\Vert\sum_{i=1}^q(j_i\ot j_i)z_i\right\Vert_\pi
=\max_{1\leq i\leq q}\norm{z_i}_\pi.
\end{equation}
The lower bound follows by applying the contraction $p_i\ot p_i$.
For the upper bound, first take algebraic tensors and
$c>\max_i\norm{z_i}_\pi$. Choose representations
\[
z_i=\sum_k x_{ik}\ot y_{ik},\qquad
\sum_k\norm{x_{ik}}\norm{y_{ik}}<c,
\]
discarding terms with a zero factor. Choose a finite-valued random pair
$(a_i,b_i)$ taking the value
\[
\left(\frac{\sqrt c\,x_{ik}}{\norm{x_{ik}}},
      \frac{\sqrt c\,y_{ik}}{\norm{y_{ik}}}\right)
\quad\text{with probability}\quad
\frac{\norm{x_{ik}}\norm{y_{ik}}}{c},
\]
and taking $(0,0)$ with the remaining probability. Then
$\mathbb E(a_i\ot b_i)=z_i$ and both factor norms are at most
$\sqrt c$. Make these choices independently and let
$\epsi_1,\ldots,\epsi_q$ be independent signs, independent
also of the pairs, taking the values $1$ and $-1$ with equal
probabilities. For
\[
a=(\epsi_i a_i)_{i=1}^q,
\qquad b=(\epsi_i b_i)_{i=1}^q,
\]
we have $\norm{a}\norm{b}\leq c$. Expanding the tensor and averaging
the signs kills each term with distinct coordinate indices. Thus
\[
\mathbb E(a\ot b)=\sum_{i=1}^q(j_i\ot j_i)z_i,
\qquad
\left\Vert\sum_{i=1}^q(j_i\ot j_i)z_i\right\Vert_\pi\leq c.
\]
Let $c$ decrease to the maximum of the projective norms. To pass to
completed tensors, approximate each $z_i$ by algebraic tensors.
The sum of the coordinate tensor maps is continuous by the preliminary
bound $\norm{\sum_i(j_i\ot j_i)z_i}_\pi\leq\sum_i\norm{z_i}_\pi$.
This proves \eqref{eq:diagonal-block-max} on the completions.

Each $p_i$ is a contractive surjective homomorphism. Applying
$p_i\ot p_i$ to an approximate diagonal of $E$ gives an approximate
diagonal of $E_i$: for centrality, lift a test element using $j_i$,
and for multiplication use $p_i(1_E)=1_{E_i}$. Hence
$\operatorname{AM}(E_i)\leq\operatorname{AM}(E)$.
This proves the equality if some constant on the right is infinite.
Otherwise choose $c>\max_i\operatorname{AM}(E_i)$ and, in each
$E_i\widehat\otimes_\pi E_i$, an approximate diagonal bounded by $c$.
Index their diagonal-block sums by the finite product of the original
directed sets. Equation~\eqref{eq:diagonal-block-max} bounds these sums
by $c$. Their multiplication converges coordinatewise, hence in the
finite maximum norm, to $1_E$. Their module defects have the same
diagonal-block form; the same equation and the finiteness of $q$
give convergence to zero for every element of $E$. They therefore
form an approximate diagonal of $E$ bounded by $c$. Taking the
infimum over such $c$ proves the reverse inequality.
\end{proof}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Two-dimensional fibres and sharp constants}
\label{sec:two-dimensional}
\begin{lemma}
\label{lem:fibre-classification}
A unital semisimple subalgebra $B$ of $\M_2$ is either $\Cbb \I_2$, $\M_2$, or $\Cbb p+\Cbb(\I_2-p)$ for a rank-one idempotent $p$. In particular, this conclusion holds when $B$ is amenable.
\end{lemma}
% dep-owner: SIM.lem:fibre-classification
\begin{proof}
A finite-dimensional semisimple complex algebra is a direct sum of full matrix algebras. Its faithful unital representation on $\Cbb^2$ is a direct sum of simple modules. Counting their dimensions leaves only a scalar representation, the sum of two distinct one-dimensional representations, and the two-dimensional simple representation of $\M_2$. In the middle case the two central primitive idempotents have rank one and sum to $\I_2$. Finally, a finite-dimensional unital amenable operator algebra is algebraically isomorphic to a finite-dimensional $\C^*$-algebra by \cite[Corollary 7.4.14 p.~291]{BLM04}. Such a $\C^*$-algebra has zero radical: if $x$ lies in its radical, so does $x^*x$, whose spectral radius and hence norm vanish. The radical is invariant under algebra isomorphisms, which proves semisimplicity.
\end{proof}

For a rank-one idempotent $p \in \M_2$, put
\begin{equation}
\label{eq:rank-one-definitions}
q \ov{\mathrm{def}}{=} \I_2-p, \quad u \ov{\mathrm{def}}{=} 2p-\I_2, \quad s \ov{\mathrm{def}}{=} \norm{u}, \quad k \ov{\mathrm{def}}{=} p^*p+q^*q.
\end{equation}
The two primitive idempotents of $B_p = \Cbb p+\Cbb q$ are $p$ and $q$.

\begin{prop}
\label{prop:sharp-fibre}
With the notation \eqref{eq:rank-one-definitions}, the following assertions hold.
\begin{enumerate}
\item The least cost of a similarity transforming $B_p$ into a selfadjoint subalgebra of $\M_2$ is $s$.
\item The amenability constant is
\begin{equation}
\label{eq:fibre-AM}
\operatorname{AM}(B_p) = \frac{1+s^2}{2}.
\end{equation}
\item The matrices
\begin{equation}
\label{eq:g-h-fibre}
g = \frac{2k}{\Tr(k)}, \quad h = \frac{g}{\sqrt{\det g}}
\end{equation}
satisfy $hp = p^*h$, $\det h = 1$, and
\begin{equation}
\label{eq:g-h-spectrum}
\norm{g-\I_2} = \frac{s^2-1}{s^2+1}, \quad
\sigma(h) = \{s^{-1},s\}.
\end{equation}
The matrices $g$ and $h$ are unchanged when $p$ and $q$ are interchanged, and their construction commutes with $*$-automorphisms of $\M_2$.
\end{enumerate}
\end{prop}
% dep-owner: SIM.prop:sharp-fibre
\begin{proof}
Choose an orthonormal basis whose first vector spans $\Ran p$, and change the phase of the second vector if necessary. In this basis,
\begin{equation}
\label{eq:p-normal-form}
p = \begin{bmatrix}1&t\\0&0\end{bmatrix}, \quad
q = \begin{bmatrix}0&-t\\0&1\end{bmatrix}, \quad t \geq 0.
\end{equation}
From \eqref{eq:p-normal-form}, a direct computation gives
\begin{equation}
\label{eq:s-t}
s = \sqrt{1+t^2}+t, \quad
k = \begin{bmatrix}1&t\\t&1+2t^2\end{bmatrix}, \quad
\det k = 1+t^2.
\end{equation}
By \eqref{eq:s-t}, the eigenvalues of $g = \frac{k}{1+t^2}$ are $1 \pm \frac{t}{\sqrt{1+t^2}}$. Hence the eigenvalues of $h = \frac{k}{\sqrt{1+t^2}}$ are $\sqrt{1+t^2}\pm t$, which proves \eqref{eq:g-h-spectrum}. Also $kp = p^*k$, by the identities $pq = qp = 0$. Scalar normalization preserves this relation. The last assertion follows because the formulas use only algebraic operations, the adjoint, trace and determinant, and because every $*$-automorphism of $\M_2$ is unitary conjugation.

The relation $hp = p^*h$ implies that $h^{\frac{1}{2}}ph^{-\frac{1}{2}}$ is an orthogonal projection. The cost of this similarity is $s$, by \eqref{eq:g-h-spectrum}. Conversely, if $S B_p S^{-1}$ is selfadjoint, it is a commutative $\C^*$-algebra. Its idempotent $SpS^{-1}$ is therefore an orthogonal projection, and $SuS^{-1}$ is a selfadjoint unitary. Consequently,
\begin{equation*}
s = \norm{u} \leq \norm{S^{-1}}\norm{SuS^{-1}}\norm{S} = \norm{S}\norm{S^{-1}}.
\end{equation*}
This proves assertion 1.

We now prove assertion 2. The only diagonal in $B_p\ot B_p$ is
\begin{equation}
\label{eq:unique-fibre-diagonal}
d = p\ot p+q\ot q = \frac{1}{2}(\I_2\ot \I_2+u\ot u).
\end{equation}
Indeed, commutation with $p$ eliminates the mixed terms in the basis $p\ot p,p\ot q,q\ot p,q\ot q$, and $\mu(d) = \I_2$ determines the other coefficients. Since $B_p\widehat\otimes_\pi B_p$ is finite-dimensional, every bounded approximate diagonal has a cluster point which is a diagonal. Hence $\operatorname{AM}(B_p) = \norm{d}_\pi$. Equation~\eqref{eq:unique-fibre-diagonal} gives $\norm{d}_\pi \leq \frac{1}{2}(1+s^2)$.

To prove the reverse inequality, let
\begin{equation*}
v = \frac{1}{\sqrt{1+s^2}}\begin{bmatrix}1\\s\end{bmatrix}, \quad
w = \frac{1}{\sqrt{1+s^2}}\begin{bmatrix}s\\-1\end{bmatrix}.
\end{equation*}
These vectors are orthonormal and $uv = sw$. Thus, for $a = \lambda \I_2+\mu u$, we have
\begin{equation}
\label{eq:ellipsoid-fibre}
|\lambda|^2+s^2|\mu|^2 = \norm{av}^2 \leq \norm{a}^2.
\end{equation}
Define a complex-bilinear form on $B_p$ by
\begin{equation*}
\beta(\lambda \I_2+\mu u,\lambda'\I_2+\mu'u) = \lambda\lambda'+s^2\mu\mu'.
\end{equation*}
The Cauchy--Schwarz inequality and \eqref{eq:ellipsoid-fibre} give $\norm{\beta} \leq 1$. Therefore
\begin{equation*}
\norm{d}_\pi \geq |\beta(d)| \ov{\eqref{eq:unique-fibre-diagonal}}{=} \frac{1+s^2}{2}.
\end{equation*}
This proves \eqref{eq:fibre-AM}.
\end{proof}

\begin{remark}\normalfont
The determinant normalization in \eqref{eq:g-h-fibre} balances the extreme eigenvalues of the metric. The trace normalization preceding it is used for a different purpose: it places $g-\I_2$ in a convex norm ball of traceless selfadjoint matrices. This separation between extension and normalization will preserve the optimal constant in the global construction.
\end{remark}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Global similarities and the proof of the main theorem}
\label{sec:gluing}
% dep-owner: SIM.thm:main
\begin{proof}[of Theorem~\ref{thm:main}]
We first construct a similarity under the fibrewise condition in Theorem~\ref{thm:main}. No amenability assumption is used in this construction.

Suppose that every $A_x$ is semisimple and that $K = \mathrm{K}(A) < \infty$. Let
\begin{equation}
\label{eq:strata}
Z \ov{\mathrm{def}}{=} \{x \in X:A_x = \Cbb \I_2\}, \quad U \ov{\mathrm{def}}{=} X\setminus Z, \quad
F \ov{\mathrm{def}}{=} \{x \in U:\dim A_x = 2\}.
\end{equation}
For the sets in \eqref{eq:strata}, we first observe that $x \mapsto \dim A_x$ is lower semicontinuous. Indeed, finitely many sections whose values are linearly independent at one point remain linearly independent on a neighbourhood. Hence $Z$ is closed, $U$ is open, and $F$ is closed in $U$. Every fibre over $U \setminus F$ is $\M_2$.

For $x \in F$, define $g_x$ and $h_x$ by \eqref{eq:g-h-fibre}, using either primitive idempotent of $A_x$. These functions are continuous on $F$. To check this locally, fix $x_0 \in F$ and choose $a \in A$ with $a(x_0)$ nonscalar. Its two eigenvalues are distinct. On a neighbourhood of $x_0$, they admit continuous branches $\lambda_1,\lambda_2$, and
\begin{equation}
\label{eq:spectral-idempotent}
p_x = \frac{a(x)-\lambda_2(x)\I_2}{\lambda_1(x)-\lambda_2(x)}, \quad x \in F,
\end{equation}
is a primitive idempotent of $A_x$. Formula~\eqref{eq:g-h-fibre} is therefore locally continuous. Its invariance under permutation makes the local definitions agree.

Set
\begin{equation}
\label{eq:radius}
r 
\ov{\mathrm{def}}{=} \frac{K^2-1}{K^2+1} 
< 1.
\end{equation}
By Proposition~\ref{prop:sharp-fibre}, the map $x \mapsto g_x-\I_2$ takes its values in the convex set
\begin{equation*}
\mathcal V_r 
\ov{\mathrm{def}}{=} \{v \in (\M_2)_{\sa}:\Tr(v) = 0,\ \norm{v} \leq r\}.
\end{equation*}
Dugundji's extension theorem \cite[Theorem 4.1]{Dug51}, applied to the metric space $U$ and its closed subset $F$, gives a continuous extension $v \co U \to \mathcal V_r$. If $F$ is empty, take $v = 0$. Put
\begin{equation}
\label{eq:global-metric}
g(x) \ov{\mathrm{def}}{=} \I_2+v(x), \quad
h(x) \ov{\mathrm{def}}{=} \frac{g(x)}{\sqrt{\det g(x)}} \quad(x \in U), \quad
h(x) \ov{\mathrm{def}}{=} \I_2 \quad(x \in Z).
\end{equation}
The eigenvalues of $v(x)$ are $\lambda$ and $-\lambda$, with $|\lambda| \leq r$. Consequently, $g(x)$ is positive invertible, and the eigenvalues of $h(x)$ are
\begin{equation*}
\sqrt{\frac{1+\lambda}{1-\lambda}}, \quad
\sqrt{\frac{1-\lambda}{1+\lambda}}.
\end{equation*}
Equations~\eqref{eq:radius} and \eqref{eq:global-metric} imply \eqref{eq:main-metric}. The function $h$ is continuous on $U$ and Borel on $X$.

For any $a \in A$, define $J(a)(x) = h(x)^{-1}a(x)^*h(x)$. This is continuous on $U$. If $z \in Z$, write $a(z) = \lambda \I_2$. Then
\begin{equation}
\label{eq:continuity-at-scalar}
\norm{J(a)(x)-\overline\lambda \I_2}
\leq K^2\norm{a(x)-\lambda \I_2} \to 0 \quad\text{as }x \to z.
\end{equation}
Thus $J(a)$ is continuous on $X$. Its value belongs to $A_x$ at every point: this follows from Proposition~\ref{prop:sharp-fibre} on $F$, and is immediate on scalar and full matrix fibres. Lemma~\ref{lem:localization} gives
\begin{equation*}
J(a) \in A \quad\text{for any }a \in A.
\end{equation*}
The map $J$ is conjugate-linear and antimultiplicative, and $J^2 = \Id_A$, because $h$ is positive. It follows that $h^{-1}A^\dagger h = A$ as algebras of bounded functions.

Write $s(x) = h(x)^{\frac{1}{2}}$. The same argument as in \eqref{eq:continuity-at-scalar}, with bound $K$ instead of $K^2$, shows that $\Theta(a) = sas^{-1}$ is continuous on $X$ for any $a \in A$. The image $D \ov{\mathrm{def}}{=} \Theta(A)$ is norm closed, since both $\Theta$ and its inverse on its range are bounded. Also,
\begin{equation*}
\Theta(a)^* = sJ(a)s^{-1} = \Theta(J(a)),
\end{equation*}
so $D$ is selfadjoint. The map $\Theta$ in \eqref{eq:main-isomorphism} fixes $\C(X)\I_2$ pointwise, hence Lemma~\ref{lem:subhomogeneous} shows that $D$ is nuclear. At every matrix level, conjugation by $I_n\ot s(x)$ gives
\begin{equation*}
\norm{\Theta}_{\cb} \leq K, \quad \norm{\Theta^{-1}}_{\cb} 
\leq K.
\end{equation*}
In particular, $A$ is amenable and Lemma~\ref{lem:amenability-transport} gives $\operatorname{AM}(A) \leq K^2$.

Conversely, suppose that $A$ is amenable. Evaluation at $x$ and Lemma~\ref{lem:amenability-transport} give $\operatorname{AM}(A_x) \leq \operatorname{AM}(A)$. Lemma~\ref{lem:fibre-classification} gives semisimplicity and the stated fibre types. For $x \in F$, Proposition~\ref{prop:sharp-fibre} yields
\begin{equation*}
\frac{1+\norm{2p_x-\I_2}^2}{2}
\ov{\eqref{eq:fibre-AM}}{=} \operatorname{AM}(A_x)
\leq \operatorname{AM}(A).
\end{equation*}
Taking the supremum gives $K < \infty$ and the lower bound in \eqref{eq:main-AM}. If $F$ is empty, this lower bound is simply $1 \leq \operatorname{AM}(A)$, which follows from \eqref{eq:approximate-diagonal} and the contractivity of multiplication.

It remains to verify the exact spatial cost defined in \eqref{eq:atomic-cost}. The diagonal operator $S \ov{\mathrm{def}}{=} \bigoplus_{x \in X}s(x)$ on $H_X$ has $\norm{S},\norm{S^{-1}} \leq \sqrt K$, and it implements $\Theta$ in the evaluation representation. Hence $s_X(A) \leq K$.

For the reverse inequality, let $T \in \B(H_X)$ be invertible and suppose that $T\pi_X(A)T^{-1}$ is selfadjoint. For any real-valued $f \in \C(X)$, the operator $T\pi_X(f\I_2)T^{-1}$ is central in this $\C^*$-algebra. It is therefore normal, and its spectrum as an operator is real, by similarity invariance of the spectrum. Hence it is selfadjoint. Taking adjoints gives
\begin{equation*}
T^*T\pi_X(f\I_2) 
= \pi_X(f\I_2)T^*T.
\end{equation*}
Since continuous scalar functions separate points, $T^*T$ is block diagonal in the representation $H_X = \bigoplus_x\Cbb^2$. Write $T^*T = \bigoplus_x k_x$. By the polar decomposition, conjugation by $(T^*T)^{\frac{1}{2}}$ also makes $\pi_X(A)$ selfadjoint. At the coordinate $x$, its image is the $\C^*$-algebra $k_x^{\frac{1}{2}}A_xk_x^{-\frac{1}{2}}$. Thus Proposition~\ref{prop:sharp-fibre} gives
\begin{equation*}
\norm{2p_x-\I_2} 
\leq \bnorm{k_x^{\frac{1}{2}}}\bnorm{k_x^{-\frac{1}{2}}} 
\leq \norm{T}\norm{T^{-1}}, \quad x \in F.
\end{equation*}
Taking the supremum proves $s_X(A) \geq K$. This completes the proof of Theorem~\ref{thm:main}.
\end{proof}

\begin{remark}\normalfont
\label{rem:separable-representation}
A separable Hilbert space suffices to implement the similarity. Indeed, let $X_0$ be a countable dense subset of $X$. Evaluation on $X_0$ is completely isometric on $\C(X,\M_2)$, and $\bigoplus_{x \in X_0}h(x)^{\frac{1}{2}}$ has cost at most $K$. To retain the exact lower bound as well, choose $X_0$ to contain a countable subset dense in $F$ for its relative topology. The function $x \mapsto \norm{2p_x-\I_2}$ is continuous on $F$, by \eqref{eq:spectral-idempotent}. Its supremum on $X_0\cap F$ is therefore $K$ when $K > 1$. The proof of the lower bound then applies to this separable representation.
\end{remark}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Locally trivial bundles of matrix algebras}
\label{sec:bundles}
Let $\mathscr M \to X$ be a locally trivial bundle of unital $\C^*$-algebras with fibre $\M_2$ and $*$-automorphisms as transition maps. We write $\Gamma(X,\mathscr M)$ for its algebra of continuous sections, with the supremum norm. Its identity section is denoted by $1$. Trace and determinant are defined fibrewise independently of the trivialization. This follows from their invariance under $*$-automorphisms of $\M_2$.

Let $A$ be a norm-closed algebra with
\begin{equation}
\label{eq:bundle-inclusion}
\C(X)1 \subset A \subset \Gamma(X,\mathscr M).
\end{equation}
Write $A_x \subset \mathscr M_x$ for the evaluation algebra. When all $A_x$ are semisimple, define $\mathrm{K}(A)$ by \eqref{eq:definition-K}, interpreted in the fibres. Choose, for each $x$, a faithful irreducible representation of $\mathscr M_x$ on $\Cbb^2$. Their direct sum defines a faithful representation $\pi_X$ of $\Gamma(X,\mathscr M)$. The value of $s_X(A)$ is independent of these choices, since two such choices are related by a block diagonal unitary.

\begin{thm}
\label{thm:bundle}
Let $X$ be a nonempty compact metrizable space and let $A$ satisfy \eqref{eq:bundle-inclusion}. Then $A$ is amenable if and only if all the algebras $A_x$ are semisimple and $\mathrm{K}(A) < \infty$. If these conditions hold, there is a bounded Borel section $h$ of $\mathscr M$, continuous outside the scalar fibres, such that
\begin{equation}
\label{eq:bundle-metric}
\det h(x) = 1, \quad \mathrm{K}(A)^{-1}1_x \leq h(x) \leq \mathrm{K}(A)1_x,
\end{equation}
and $a \mapsto h^{\frac{1}{2}}ah^{-\frac{1}{2}}$ is a $\C(X)$-linear algebra isomorphism of $A$ onto a nuclear $\C^*$-subalgebra of $\Gamma(X,\mathscr M)$. The conclusions \eqref{eq:main-costs}, \eqref{eq:main-AM} and \eqref{eq:AM-sharp-cost} remain valid.
\end{thm}
% dep-owner: SIM.thm:bundle
\begin{proof}
Suppose first that all fibres are semisimple and put $K \ov{\mathrm{def}}{=} \mathrm{K}(A) < \infty$. The fibrewise calculations of Section~\ref{sec:two-dimensional} are invariant under $*$-automorphisms. They therefore define, on the relatively closed set $F$ of two-dimensional fibres inside the nonscalar locus $U$, a continuous section $v = g-1$ of the real vector bundle of traceless selfadjoint elements of $\mathscr M$. Its norm is at most $r = \frac{K^2-1}{K^2+1}$.

We describe the extension step. Cover $U$ by trivializing open sets and choose a locally finite refinement $(U_i)$ with a subordinate continuous partition of unity $(\varphi_i)$. Such a refinement exists because $U$ is metrizable. In a trivialization over $U_i$, the section $v$ on the relatively closed set $F\cap U_i$ is a continuous map into the closed norm ball of radius $r$ in the traceless selfadjoint matrices. Dugundji's theorem extends it to that ball on all of $U_i$; if $F\cap U_i$ is empty, take the zero section. Let $v_i$ denote the resulting local section. The sum
\begin{equation*}
\widetilde v = \sum_i\varphi_i v_i
\end{equation*}
is well defined and continuous on $U$, since the sum is locally finite and each term is extended by zero outside the support of $\varphi_i$. It agrees with $v$ on $F$ and has norm at most $r$. Trace zero and selfadjointness are preserved by the transition maps and by real convex combinations.

Define $g = 1+\widetilde v$ on $U$, normalize $h = \frac{g}{\sqrt{\det g}}$ there, and set $h = 1$ on the scalar locus. The spectral calculation proving \eqref{eq:main-metric} is fibrewise, so \eqref{eq:bundle-metric} follows. The continuity argument at a scalar fibre is identical to \eqref{eq:continuity-at-scalar} in any local trivialization. The bundle version of Lemma~\ref{lem:localization} then gives $h^{-1}a^*h \in A$ for any $a \in A$. It also proves that $h^{\frac{1}{2}}ah^{-\frac{1}{2}}$ is a continuous section.

The image is $2$-subhomogeneous and nuclear. Indeed, Lemma~\ref{lem:subhomogeneous} applies to the bundle: its proof uses only central scalar functions, cutoff functions and evaluation algebras. Transporting a norm-one approximate diagonal from this image gives $\operatorname{AM}(A) \leq K^2$. Conversely, if $A$ is amenable, each fibre is amenable by evaluation, hence semisimple by Lemma~\ref{lem:fibre-classification}. Proposition~\ref{prop:sharp-fibre} then gives $\mathrm{K}(A) < \infty$ and the lower bound in \eqref{eq:main-AM}. Finally, continuous scalar functions separate the points of $X$, so the proof that any positive spatial metric in the full evaluation representation is block diagonal is unchanged. The fibrewise optimal constants are given by Proposition~\ref{prop:sharp-fibre}, which proves $s_X(A) = \mathrm{K}(A)$.
\end{proof}

\begin{remark}\normalfont
The bundle theorem does not assume that the fibres $A_x$ form a locally trivial subbundle. Their dimensions may change, and their two primitive idempotents on $F$ need not admit a global ordering. The symmetric formula $p^*p+(1-p)^*(1-p)$ is the reason that no such ordering is needed. The metrizable hypothesis is used for extension and partitions of unity on the open nonscalar locus; no extension theorem on an arbitrary nonnormal open subspace is being invoked.
\end{remark}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Similarities without full scalar localization}
\label{sec:partial-localization}

The scalar inclusion in Theorems~\ref{thm:main} and \ref{thm:bundle} is used to recover an algebra from its evaluation algebras. We give two auxiliary results which do not require that inclusion, followed by a sufficient hypothesis based on finite evaluation orbits. Throughout this section, a unital subalgebra has the same identity as its ambient algebra.

\begin{lemma}
\label{lem:central-saturation}
Let $X$ be a nonempty compact Hausdorff space and let $A$ be a unital norm-closed amenable subalgebra of $\C(X,\M_2)$. Put
\begin{equation*}
B \ov{\mathrm{def}}{=} \overline{\operatorname{span}\{fa:f \in \C(X),\ a \in A\}}.
\end{equation*}
Then $B$ is a unital norm-closed subalgebra of $\C(X,\M_2)$ containing $A$ and $\C(X)\I_2$. Moreover,
\begin{equation}
\label{eq:central-saturation}
B_x = A_x \quad(x \in X), \qquad
\operatorname{AM}(B) \leq \operatorname{AM}(A).
\end{equation}
\end{lemma}
% dep-owner: SIM.v04.L1
\begin{proof}
Scalar functions commute with matrix-valued functions, so products of finite sums in the definition of $B$ are again such finite sums. Multiplication is continuous in the supremum norm. Hence $B$ is an algebra. Taking $f = 1$ gives $A \subset B$, and taking $a = \I_2$ gives $\C(X)\I_2 \subset B$. For any $x \in X$, the evaluation algebra $A_x$ is a finite-dimensional linear subspace of $\M_2$ and is therefore closed. Every finite scalar sum has its value at $x$ in $A_x$, and its norm limits retain this property. The inclusion $A \subset B$ proves the reverse inclusion between the evaluation algebras.

We construct an approximate diagonal without identifying any balanced tensor product. On elementary tensors, put
\begin{equation*}
\Phi\big((f \ot g)\ot(a \ot b)\big) = fa \ot gb.
\end{equation*}
For finite sums $u = \sum_i f_i \ot g_i$ and $m = \sum_j a_j \ot b_j$, we have
\begin{equation*}
\Bnorm{\sum_{i,j}f_i a_j \ot g_i b_j}_{\pi}
\leq
\left(\sum_i\norm{f_i}\norm{g_i}\right)
\left(\sum_j\norm{a_j}\norm{b_j}\right).
\end{equation*}
Taking the infimum over the two finite representations gives a contractive bilinear map on the algebraic tensor products with their projective norms. Completion in each variable and linearization give a contraction
\begin{equation*}
\Phi \co
\big(\C(X)\widehat{\ot}_{\pi}\C(X)\big)
\widehat{\ot}_{\pi}
\big(A\widehat{\ot}_{\pi}A\big)
\to B\widehat{\ot}_{\pi}B.
\end{equation*}

By Lemma~\ref{lem:scalar-diagonal}, choose an approximate diagonal $(d_\alpha)$ for $\C(X)$ with $\norm{d_\alpha}_{\pi} \leq 1$ and $\mu(d_\alpha) = 1$. Let $(m_\beta)$ be an approximate diagonal for $A$ with bound $c$. On the product directed set define
\begin{equation*}
n_{\alpha,\beta} \ov{\mathrm{def}}{=} \Phi(d_\alpha \ot m_\beta).
\end{equation*}
Then $\norm{n_{\alpha,\beta}}_{\pi} \leq c$. The elementary tensor identity for multiplication extends by continuity and gives
\begin{equation*}
\mu_B(n_{\alpha,\beta})
= \mu_{\C(X)}(d_\alpha)\mu_A(m_\beta)
= \mu_A(m_\beta) \to \I_2.
\end{equation*}
For any $f \in \C(X)$ and $a \in A$, the module actions satisfy
\begin{align*}
f\cdot n_{\alpha,\beta}-n_{\alpha,\beta}\cdot f
&= \Phi\big((f\cdot d_\alpha-d_\alpha\cdot f)\ot m_\beta\big),\\
a\cdot n_{\alpha,\beta}-n_{\alpha,\beta}\cdot a
&= \Phi\big(d_\alpha\ot(a\cdot m_\beta-m_\beta\cdot a)\big).
\end{align*}
The first defect tends to zero uniformly in $\beta$, with bound $c\norm{f\cdot d_\alpha-d_\alpha\cdot f}_{\pi}$. The second tends to zero uniformly in $\alpha$, with bound $\norm{a\cdot m_\beta-m_\beta\cdot a}_{\pi}$. For their product, we have
\begin{equation*}
(fa)\cdot n_{\alpha,\beta}-n_{\alpha,\beta}\cdot(fa)
= f\cdot(a\cdot n_{\alpha,\beta}-n_{\alpha,\beta}\cdot a)
+(f\cdot n_{\alpha,\beta}-n_{\alpha,\beta}\cdot f)\cdot a.
\end{equation*}
Consequently, centrality holds for every finite scalar sum. If $b \in B$ and $b_0$ is such a sum, the remaining defect has norm at most $2c\norm{b-b_0}$. Given $\epsi > 0$, first choose $b_0$ to make this bound less than $\epsi$, and then choose the two indices to control the defect of $b_0$. This proves centrality for $b$. Thus $(n_{\alpha,\beta})$ is an approximate diagonal for $B$ with bound $c$. Taking the infimum over bounds of approximate diagonals for $A$ proves \eqref{eq:central-saturation}.
\end{proof}

\begin{remark}\normalfont
\label{rem:saturation-descent}
If $X$ is metrizable, Theorem~\ref{thm:main} applies to $B$ in Lemma~\ref{lem:central-saturation}. Its transported involution need not preserve $A$. Indeed, the graph algebra in Remark~\ref{rem:central-constraint} has selfadjoint central saturation and full matrix evaluation algebras, while the original graph is not selfadjoint. Thus saturation provides an amenable over-algebra with the same evaluation algebras, but does not supply descent of its particular involution.
\end{remark}

Recall that $\pi_X$ denotes the direct sum of the evaluations on $H_X \ov{\mathrm{def}}{=} \bigoplus_{x \in X}\Cbb^2$. The next proposition concerns the form of an existing similarity.

\begin{prop}
\label{prop:positive-evaluation-replacement}
Let $X$ be a nonempty compact Hausdorff space and let $A$ be a unital norm-closed subalgebra of $\C(X,\M_2)$. Suppose that $S$ is an invertible operator on $H_X$ and $S\pi_X(A)S^{-1}$ is selfadjoint. Then there is a positive invertible operator
\begin{equation*}
R = \bigoplus_{x \in X}R_x, \qquad R_x \in \M_2,
\end{equation*}
such that $R\pi_X(A)R^{-1}$ is selfadjoint and
\begin{equation*}
\norm{R} \leq \norm{S}, \qquad
\norm{R^{-1}} \leq \norm{S^{-1}}.
\end{equation*}
The involutions transported to $A$ by $S$ and $R$ are equal. In particular, the infimum of the similarity costs is unchanged if the implementing operators are required to be positive and block diagonal, with value $+\infty$ if there is no implementing similarity.
\end{prop}
% dep-owner: SIM.v06.positive-evaluation-replacement
\begin{proof}
We identify $A$ with its faithful isometric image $\pi_X(A)$. Since the entire algebra $SAS^{-1}$ is selfadjoint, the formula
\begin{equation*}
J(a) \ov{\mathrm{def}}{=} S^{-1}(SaS^{-1})^*S \quad(a \in A)
\end{equation*}
defines a bounded conjugate-linear antimultiplicative bijection from $A$ onto $A$, with $J^2 = \Id_A$. Put $K \ov{\mathrm{def}}{=} S^*S$. Multiplying $SJ(a)S^{-1} = S^{-*}a^*S^*$ on the left by $S^*$ and on the right by $S$ gives
\begin{equation}
\label{eq:replacement-intertwining}
KJ(a) = a^*K, \qquad
\norm{S^{-1}}^{-2}I_{H_X} \leq K \leq \norm{S}^2I_{H_X}.
\end{equation}

For any $x \in X$, let $V_x \co \Cbb^2 \to H_X$ be the evaluation-summand inclusion and put $P_x \ov{\mathrm{def}}{=} V_x^*KV_x$. Both $a$ and $J(a)$ are block diagonal, since they belong to $A$. Hence
\begin{equation*}
J(a)V_x = V_xJ(a)(x), \qquad V_x^*a^* = a(x)^*V_x^*.
\end{equation*}
Compression of \eqref{eq:replacement-intertwining} therefore gives
\begin{equation}
\label{eq:replacement-compression}
P_xJ(a)(x) = a(x)^*P_x, \qquad
\norm{S^{-1}}^{-2}\I_2 \leq P_x \leq \norm{S}^2\I_2.
\end{equation}
This argument does not require $K$ to commute with the summand projections.

For completeness, the positive square root of a positive invertible matrix $P \in \M_2$ is given by
\begin{equation}
\label{eq:positive-two-by-two-root}
P^{\frac{1}{2}}
= \frac{P+\sqrt{\det P}\I_2}{\sqrt{\Tr(P)+2\sqrt{\det P}}}.
\end{equation}
Indeed, Cayley--Hamilton gives $P^2-\Tr(P)P+\det(P)\I_2 = 0$, so the square of the numerator is $(\Tr(P)+2\sqrt{\det P})P$. The numerator is positive invertible and the denominator is positive. The formula therefore defines a positive matrix whose square is $P$. Diagonalizing the positive matrix $P$ shows that its two eigenvalues are replaced by their positive square roots.

Set $R_x \ov{\mathrm{def}}{=} P_x^{\frac{1}{2}}$ using \eqref{eq:positive-two-by-two-root}. The spectral bounds in \eqref{eq:replacement-compression} give
\begin{equation*}
\norm{R_x} \leq \norm{S}, \qquad
\norm{R_x^{-1}} \leq \norm{S^{-1}} \quad(x \in X).
\end{equation*}
Thus $R = \bigoplus_xR_x$ and $\bigoplus_xR_x^{-1}$ define bounded mutually inverse positive operators on $H_X$. These definitions use the usual Hilbert direct sum, and require no measurability of the fields. Put $L \ov{\mathrm{def}}{=} R^2 = \bigoplus_xP_x$. The relations in \eqref{eq:replacement-compression} imply $LJ(a) = a^*L$, first on finite-support vectors and then on $H_X$ by continuity. Consequently,
\begin{equation*}
RJ(a)R^{-1} = R^{-1}a^*R = (RaR^{-1})^*.
\end{equation*}
Since $J(A) = A$, this proves adjoint closure of $RAR^{-1}$ and equality of the transported involutions. The image is norm closed because conjugation by $R$ is a bounded invertible map. It is therefore a $\C^*$-algebra. The two norm bounds prove the cost estimate.

Every positive block diagonal implementing similarity is an implementing similarity without restrictions. Conversely, the construction produces one with no greater cost from any implementing $S$. These two observations prove equality of the infima. They also show that the two classes are simultaneously empty or nonempty, which gives the stated convention at $+\infty$.
\end{proof}

\begin{remark}\normalfont
Proposition~\ref{prop:positive-evaluation-replacement} starts with a global similarity, which supplies the common involution $J$ on $A$. Independent choices of metrics on the evaluation algebras do not supply this map. %Thus the proposition does not prove existence of a similarity in Question~\ref{q:without-centre}.
\end{remark}

We now give a sufficient condition in which identifications between evaluations are prescribed by a finite-group cocycle.

\begin{thm}[Finite orbit descent]
\label{thm:finite-orbit-descent}
Let $X$ be a nonempty compact metrizable space and let a finite group $G$ act freely and continuously on $X$. Suppose that continuous maps $T_g \co X \to \operatorname{GL}_2(\Cbb)$ satisfy
\begin{equation}
\label{eq:finite-cocycle}
T_e(x) = \I_2, \qquad
T_{gh}(x) = T_g(hx)T_h(x), 
\quad g,h \in G,\ x \in X.
\end{equation}
Let $A$ be a unital norm-closed amenable subalgebra of $\C(X,\M_2)$ such that $\C(X)^G\I_2 \subset A$ and
\begin{equation}
\label{eq:finite-covariance}
a(gx) = T_g(x)a(x)T_g(x)^{-1}
\quad(a \in A,\ g \in G,\ x \in X).
\end{equation}
Then $\pi_X(A)$ is similar to a nuclear $\C^*$-algebra.
\end{thm}

\begin{proof}
We first replace the cocycle by a unitary cocycle. Define
\begin{equation*}
h_0(x) \ov{\mathrm{def}}{=} \frac{1}{|G|}\sum_{k \in G}T_k(x)^*T_k(x),
\qquad r(x) \ov{\mathrm{def}}{=} h_0(x)^{\frac{1}{2}}.
\end{equation*}
The function $h_0$ is continuous and satisfies $h_0(x) \geq \frac{1}{|G|}\I_2$ because $T_e = \I_2$. Compactness gives a uniform upper bound. Formula~\eqref{eq:positive-two-by-two-root} therefore shows that $r$ and $r^{-1}$ are continuous and uniformly bounded. For any $g \in G$, reindexing the finite sum by $k \mapsto kg$ gives
\begin{align*}
h_0(gx)
&\ov{\eqref{eq:finite-cocycle}}{=}
\frac{1}{|G|}\sum_{k \in G}T_g(x)^{-*}T_{kg}(x)^*T_{kg}(x)T_g(x)^{-1}\\
&= T_g(x)^{-*}h_0(x)T_g(x)^{-1}.
\end{align*}
Put
\begin{equation*}
U_g(x) \ov{\mathrm{def}}{=} r(gx)T_g(x)r(x)^{-1}.
\end{equation*}
Then
\begin{equation*}
U_g(x)^*U_g(x)
= r(x)^{-1}T_g(x)^*h_0(gx)T_g(x)r(x)^{-1}
= \I_2.
\end{equation*}
Hence $U_g(x)$ is unitary. Multiplication and \eqref{eq:finite-cocycle} also give
\begin{equation*}
U_g(hx)U_h(x)
= r(ghx)T_g(hx)T_h(x)r(x)^{-1}
= U_{gh}(x).
\end{equation*}

The map $\theta(a) \ov{\mathrm{def}}{=} rar^{-1}$ is a bounded algebra isomorphism on $\C(X,\M_2)$ with bounded inverse. It fixes scalar functions, and \eqref{eq:finite-covariance} gives
\begin{equation*}
\theta(a)(gx) = U_g(x)\theta(a)(x)U_g(x)^*.
\end{equation*}
Thus $A' \ov{\mathrm{def}}{=} \theta(A)$ is a unital norm-closed subalgebra of the algebra of continuous $U$-equivariant fields. It is amenable. Indeed, if $(m_\beta)$ is a bounded approximate diagonal for $A$, then $(\theta\ot\theta)m_\beta$ is uniformly bounded by $\norm{\theta}^2\sup_\beta\norm{m_\beta}_{\pi}$. For $a' = \theta(a)$ its centrality defect is the image of $a\cdot m_\beta-m_\beta\cdot a$, and its product is $\theta(\mu(m_\beta)) \to \I_2$. This verifies both approximate-diagonal conditions for $A'$.

Let $Y$ be the orbit space and let $q \co X \to Y$ be the quotient map. We record the topology needed to apply Theorem~\ref{thm:bundle}. Choose a compatible metric $d$ on $X$ and put
\begin{equation*}
d_0(x,z) \ov{\mathrm{def}}{=} \max_{g \in G}d(gx,gz), \qquad
\delta(q(x),q(z)) \ov{\mathrm{def}}{=} \min_{g \in G}d_0(x,gz).
\end{equation*}
The metric $d_0$ is compatible with the topology of $X$ and is $G$-invariant. Reindexing the finite minimum shows that $\delta$ is independent of representatives and symmetric. Distinct finite orbits have positive distance. If $g,h$ attain the minima for $(q(x),q(z))$ and $(q(z),q(w))$, then
\begin{equation*}
\delta(q(x),q(w))
\leq d_0(x,ghw)
\leq d_0(x,gz)+d_0(gz,ghw)
= \delta(q(x),q(z))+\delta(q(z),q(w)).
\end{equation*}
This proves the triangle inequality. The inverse image of a $\delta$-ball is a finite union of $d_0$-balls. Hence the map from $X$ to the metric space $(Y,\delta)$ is continuous. Its quotient topology agrees with this metric topology, since the induced continuous bijection from the compact quotient onto the Hausdorff metric space is a homeomorphism. In particular, $Y$ is nonempty compact metrizable.

Freeness makes the points $gx$, for $g \in G$, pairwise distinct. Choose pairwise disjoint open neighborhoods $O_g$ of these points and put $V \ov{\mathrm{def}}{=} \bigcap_{g \in G}g^{-1}O_g$. Then $x \in V$ and the open sets $gV$ are pairwise disjoint. The map $q$ is open because $q^{-1}(q(W)) = \bigcup_g gW$ for any open $W \subset X$. Thus $q|_V$ is a homeomorphism onto $q(V)$, and $q^{-1}(q(V))$ is the disjoint union of the sheets $gV$. This constructs a finite covering.

The formula
\begin{equation*}
g\cdot(x,b) \ov{\mathrm{def}}{=} (gx,U_g(x)bU_g(x)^*)
\end{equation*}
defines a continuous action on $X \times \M_2$, by the cocycle identity for $U$. Let $\mathscr E$ be its orbit space, with projection $[x,b] \mapsto q(x)$ onto $Y$. Above $q(V)$, choose the unique representative in the sheet $V$. The map
\begin{equation*}
(y,b) \mapsto [(q|_V)^{-1}(y),b]
\end{equation*}
is a product chart for $\mathscr E$. Its inverse is continuous: on the sheet $gV$, it is obtained by the continuous conjugation $b \mapsto U_g(v)^*bU_g(v)$ with $v \in V$. This formula is constant on the equivalence classes and hence descends through the quotient map. On chart overlaps, the group element relating two local lifts is locally constant, because the covering sheets are disjoint and open. The transition in the matrix coordinate is conjugation by the corresponding continuous unitary $U_g$. Thus $\mathscr E$ is a locally trivial bundle of unital $\M_2$ $\C^*$-algebras with $*$-automorphism transition maps.

For any $x \in X$, the map $j_x \co \M_2 \to \mathscr E_{q(x)}$ defined by $j_x(b) = [x,b]$ is an isometric unital $*$-isomorphism. Injectivity follows from freeness, and every class over $q(x)$ has a representative based at $x$. A continuous $U$-equivariant field $b$ defines a section
\begin{equation*}
\Psi(b)(q(x)) \ov{\mathrm{def}}{=} j_x(b(x)).
\end{equation*}
Covariance makes this independent of the representative $x$. In the product charts just constructed, it is the restriction of $b$ to the chosen local sheet, so it is continuous. Conversely, a continuous section $s$ defines the field $b(x) = j_x^{-1}(s(q(x)))$. The same charts prove continuity of this field, and the definition of the equivalence relation gives its $U$-covariance. Products, adjoints and identities are preserved, and the supremum norms agree since $q$ is onto and the transition maps are isometric. Consequently, $\Psi$ is an isometric unital $*$-isomorphism from the continuous equivariant field algebra onto $\Gamma(Y,\mathscr E)$.

Put $B \ov{\mathrm{def}}{=} \Psi(A')$. It is norm closed, unital and amenable. The last assertion follows by applying $\Psi\ot\Psi$ to the approximate diagonal for $A'$ and using the same product and module identities as for $\theta$. For any $f \in \C(Y)$, the scalar function $f\circ q$ is continuous and $G$-invariant. Its scalar field belongs to $A$ by hypothesis and is fixed by $\theta$. Its image under $\Psi$ is $f1_{\mathscr E}$. Hence
\begin{equation*}
\C(Y)1_{\mathscr E} \subset B \subset \Gamma(Y,\mathscr E).
\end{equation*}
All the hypotheses of Theorem~\ref{thm:bundle} now hold for this descended algebra.

By that theorem, there are $K \geq 1$ and a bounded positive Borel section $h_{\mathscr E}$ with
\begin{equation*}
K^{-1}1_{\mathscr E} \leq h_{\mathscr E} \leq K1_{\mathscr E},
\end{equation*}
such that
\begin{equation*}
D \ov{\mathrm{def}}{=}
h_{\mathscr E}^{\frac{1}{2}}Bh_{\mathscr E}^{-\frac{1}{2}}
\end{equation*}
is a nuclear $\C^*$-subalgebra of $\Gamma(Y,\mathscr E)$. Define pointwise
\begin{equation*}
\widetilde h(x) \ov{\mathrm{def}}{=} j_x^{-1}(h_{\mathscr E}(q(x))),
\qquad
S_x \ov{\mathrm{def}}{=} \widetilde h(x)^{\frac{1}{2}}r(x).
\end{equation*}
The same upper and lower bounds hold for $\widetilde h(x)$. Consequently,
\begin{equation*}
\sup_x\norm{S_x} \leq \sqrt{K}\norm{r}_{\infty}, \qquad
\sup_x\norm{S_x^{-1}} \leq \sqrt{K}\norm{r^{-1}}_{\infty}.
\end{equation*}
Thus $S = \bigoplus_x S_x$ is a bounded invertible operator on the original evaluation space $H_X$. For any $a \in A$, the field corresponding to the section
$h_{\mathscr E}^{\frac{1}{2}}\Psi(\theta(a))h_{\mathscr E}^{-\frac{1}{2}}$ has value
\begin{equation*}
\widetilde h(x)^{\frac{1}{2}}r(x)a(x)r(x)^{-1}
\widetilde h(x)^{-\frac{1}{2}}
= S_xa(x)S_x^{-1}
\end{equation*}
at $x$. Therefore
\begin{equation*}
S\pi_X(A)S^{-1} = \pi_X(\Psi^{-1}(D)).
\end{equation*}
The right-hand side is $*$-isomorphic to $D$, since both $\Psi^{-1}$ and the full evaluation representation are faithful isometric $*$-homomorphisms. It is a nuclear $\C^*$-algebra. This proves the assertion.
\end{proof}

\begin{remark}\normalfont
\label{rem:finite-orbit-boundary}
If $G$ is nontrivial, freeness supplies two distinct points in every orbit. A continuous scalar function separating two such points is not $G$-invariant and cannot satisfy \eqref{eq:finite-covariance}. Hence the hypotheses of Theorem~\ref{thm:finite-orbit-descent} permit algebras which do not contain $\C(X)\I_2$. They form a sufficient class specified by extra orbit data. No action or cocycle is reconstructed here for an arbitrary amenable subalgebra.

Freeness is used to construct a locally trivial quotient bundle. For a nonfree action the corresponding fibre may have a nontrivial stabilizer, and that construction does not apply with fibre $\M_2$ unchanged. The proof also makes no continuity assertion for $\widetilde h$ at scalar fibres. Continuity of the conjugated fields follows from Theorem~\ref{thm:bundle} and the section correspondence. %Question~\ref{q:without-centre} remains open in its unrestricted form.
\end{remark}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Examples, optimality and continuity of the metric}
\label{sec:examples}
\begin{example}\normalfont
\label{ex:sharp}
For $t \geq 0$, let $p_t \ov{\mathrm{def}}{=} \begin{bmatrix}1&t\\0&0\end{bmatrix}$ and $A_t \ov{\mathrm{def}}{=} \Cbb p_t+\Cbb(\I_2-p_t)$. Take $X$ to be a one-point space. Proposition~\ref{prop:sharp-fibre} gives
\begin{equation*}
s_X(A_t) = \sqrt{1+t^2}+t, \quad
\operatorname{AM}(A_t) = \frac{1+(\sqrt{1+t^2}+t)^2}{2}.
\end{equation*}
Hence equality holds in \eqref{eq:AM-sharp-cost}. Conversely, any $K \geq 1$ is obtained by taking $t = \frac{1}{2}(K-K^{-1})$.
\end{example}

\begin{example}\normalfont
\label{ex:no-continuous}
There need not be a continuous matrix-valued similarity, even for a noncommutative algebra covered by Theorem~\ref{thm:main}. Let $X = \{0\}\cup\{\frac{1}{n}:n \geq 1\}$ and fix $t > 0$. Put $B_0 \ov{\mathrm{def}}{=} \Cbb p_0+\Cbb(\I_2-p_0)$ and $B_t \ov{\mathrm{def}}{=} \Cbb p_t+\Cbb(\I_2-p_t)$, with $p_t$ as in Example~\ref{ex:sharp}. Define
\begin{equation*}
B_n = \begin{cases}
\M_2,&n \equiv 0\pmod 3,\\
B_0,&n \equiv 1\pmod 3,\\
B_t,&n \equiv 2\pmod 3,
\end{cases}
\end{equation*}
and let $A$ consist of the continuous sections $a$ with $a(0) \in \Cbb \I_2$ and $a(\frac{1}{n}) \in B_n$. This is a norm-closed algebra containing $\C(X)\I_2$. Its evaluation algebras are the prescribed ones: a section supported at an isolated point realizes any element of $B_n$. The algebra is noncommutative because some fibres are $\M_2$, and Theorem~\ref{thm:main} shows that it is amenable with $s_X(A) = \sqrt{1+t^2}+t$.

Suppose that an invertible $s \in \C(X,\M_2)$ satisfies $sAs^{-1} = (sAs^{-1})^\dagger$. Put $k(x)  \ov{\mathrm{def}}{=} s(x)^*s(x)$. Evaluation shows that $s(\frac{1}{n})B_ns(\frac{1}{n})^{-1}$ is selfadjoint. On the two-dimensional fibres, this implies
\begin{equation*}
k(\tfrac{1}{n})p_0 = p_0^*k(\tfrac{1}{n}) \quad(n \equiv 1\pmod 3), \quad
k(\tfrac{1}{n})p_t = p_t^*k(\tfrac{1}{n}) \quad(n \equiv 2\pmod 3).
\end{equation*}
Continuity at $0$ forces both relations for $k(0)$. The first makes $k(0)$ diagonal, say $k(0) = \diag(a,b)$ with $a,b > 0$. The second then implies $at = 0$, which is impossible. Thus no such continuous $s$ exists.
\end{example}

\begin{prop}
\label{prop:hybrid-convergence}
Under the hypotheses of Theorem~\ref{thm:main} or Theorem~\ref{thm:bundle}, put $K \ov{\mathrm{def}}{=} \mathrm{K}(A)$. The metric $h$ can be approximated by continuous positive invertible sections $h_n$ such that
\begin{equation}
\label{eq:continuous-metric-bounds}
K^{-1}1 \leq h_n \leq K1,
\end{equation}
$\pi_X(h_n) \to \bigoplus_xh(x)$ strongly, and, for any $a \in A$,
\begin{equation}
\label{eq:norm-adjoint-convergence}
h_n^{-1}a^*h_n \to J(a) \quad\text{in the norm of the ambient section algebra}.
\end{equation}
The individual sections on the left of \eqref{eq:norm-adjoint-convergence} are not asserted to belong to $A$.
\end{prop}
% dep-owner: SIM.prop:hybrid-convergence
\begin{proof}
If the scalar locus $Z$ is empty, take $h_n = h$. Otherwise, fix a compatible metric on $X$ and choose numbers $\delta_n \downarrow 0$ and functions $\chi_n \in \C(X,[0,1])$ which vanish when $\operatorname{dist}(x,Z) \leq \frac{1}{2}\delta_n$ and equal $1$ when $\operatorname{dist}(x,Z) \geq \delta_n$. Put $h_n \ov{\mathrm{def}}{=} 1+\chi_n(h-1)$. The section $h_n$ equals $1$ near $Z$ and is continuous elsewhere, so it is continuous on $X$. The bounds \eqref{eq:continuous-metric-bounds} follow by convexity of the order interval.

For $a \in A$, let $a^\circ \ov{\mathrm{def}}{=} a-\frac{1}{2}\Tr(a)1$. This is a continuous section which vanishes on $Z$. Outside the $\delta_n$-neighbourhood of $Z$, the two metrics coincide. On that neighbourhood, scalar terms are unchanged by either conjugation, and both conjugations have norm at most $K^2$. Consequently,
\begin{equation*}
\norm{h_n^{-1}a^*h_n-J(a)}
\leq 2K^2\sup_{\operatorname{dist}(x,Z)<\delta_n}\norm{a^\circ(x)} \to 0.
\end{equation*}
The last limit follows from continuity and compactness: a sequence of points approaching $Z$ has cluster points in $Z$, where $a^\circ$ vanishes. Finally, $h_n(x) \to h(x)$ at every point and the sections are uniformly bounded. This proves strong convergence in the direct sum representation, first on vectors with finite support and then on all vectors by density.
\end{proof}

\begin{example}\normalfont
\label{ex:unbounded-fibres}
Amenable fibres alone do not imply $\mathrm{K}(A) < \infty$. On the same compact sequence space, let $t_n \to\infty$, and prescribe the fibre $\Cbb p_{t_n}+\Cbb(\I_2-p_{t_n})$ at $\frac{1}{n}$ and the scalar fibre at $0$. The resulting closed $\C(X)$-subalgebra has semisimple fibres everywhere, but $\mathrm{K}(A) = \infty$. It is not amenable, since the contractive evaluations and \eqref{eq:fibre-AM} would otherwise give a uniform bound on $\frac{1}{2}(1+\norm{2p_{t_n}-\I_2}^2)$. Thus the boundedness condition in Theorem~\ref{thm:main} is necessary independently of semisimplicity.
\end{example}

\begin{remark}\normalfont
\label{rem:central-constraint}
The central module assumption cannot be omitted from the localization argument. Let $T \ov{\mathrm{def}}{=} \diag(2,1)$ and
\begin{equation*}
A_T 
\ov{\mathrm{def}}{=} \{(a,TaT^{-1}):a \in \M_2\}\subset\M_2\oplus\M_2.
\end{equation*}
Both evaluation algebras are $\M_2$, but $A_T$ is not selfadjoint: it contains $(e_{12},2e_{12})$ and does not contain $(e_{21},2e_{21})$. It is nevertheless similar to a $\C^*$-algebra, by the block diagonal similarity with blocks $\I_2$ and $T^{-1}$. Thus selfadjoint evaluation algebras do not by themselves imply selfadjointness of the section algebra. The proof of Lemma~\ref{lem:localization} specifically requires multiplication by scalar partitions of unity.
\end{remark}

\begin{remark}\normalfont
The two-by-two assumption is used in the extension argument, not only in the computation of a constant. Above the nonscalar locus, the only proper semisimple fibres are the two-dimensional commutative ones, and the remaining fibres are full matrix algebras, on which every positive metric is admissible. For $\M_d$ with $d \geq 3$, several proper noncommutative fibre types can occur. Extending a metric through those fibres does not automatically preserve their adjoint structure. The present argument does not establish the corresponding general statement in higher matrix size.
\end{remark}

% Consolidation of the fifteen v05 nodes R1--R6, W1--W3,
% E1.A/J/Theta and E2.A/G/H. This is a drafting contribution, not an audit.
% Sources: Research-collapse-v05-r02.md; Weighted-regularity-v05-r02.txt;
% Research-counterexamples-v05-r04.md. No stronger lock conclusion is claimed.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Regularity at scalar collapse}\label{sec:regularity-collapse}

The continuity of the transported sections does not require continuity
of the metric at scalar fibres. We first give quantitative versions of
this cancellation when every fibre is scalar or two-dimensional.
The estimates concern the canonical metric on the two-dimensional
fibres. They do not impose a modulus of continuity on an arbitrary
extension over a full matrix stratum.

Let $V=\{v\in\M_2:\Tr(v)=0\}$, with the matrix operator norm, and put
\[
d(v)=\frac{\Tr(v^2)}{2},\qquad
\rho(v)=\sqrt{|d(v)|},\qquad
\mathcal C_K=\{v\in V:\norm{v}\leq K\rho(v)\}\quad(K\geq1).
\]
Cayley--Hamilton gives $v^2=d(v)\I_2$ and $\det v=-d(v)$.
The only point of $\mathcal C_K$ at which $d$ vanishes is zero.
For an invertible matrix $v$, write $Q_v=v(v^*v)^{-\frac{1}{2}}$.
Define the maps on $\mathcal C_K$ by
\begin{equation}
\label{eq:cone-maps}
\mathcal F(0)=\mathcal T(0)=0,\qquad
\mathcal F(v)=\frac{\overline{d(v)}}{|d(v)|}v,\qquad
\mathcal T(v)=\rho(v)Q_v\quad(v\ne0).
\end{equation}

\begin{lemma}
\label{reg:cone-maps}\label{reg:canonical}
For all $v,w\in\mathcal C_K$,
\begin{equation}
\label{eq:cone-Lipschitz}
\norm{\mathcal F(v)-\mathcal F(w)}
\leq(1+2K^2)\norm{v-w},\qquad
\norm{\mathcal T(v)-\mathcal T(w)}\leq2K\norm{v-w}.
\end{equation}
If $u$ is a traceless involution and $p=\frac{\I_2+u}{2}$, the
canonical determinant-normalized metric of
\eqref{eq:g-h-fibre} is $h=|u|$. With this metric,
\begin{equation}
\label{eq:canonical-cone-identities}
h^{-1}(\epsi u)^*h=\mathcal F(\epsi u),\qquad
h^{\frac{1}{2}}(\epsi u)h^{-\frac{1}{2}}
=\mathcal T(\epsi u)
\quad(\epsi\in\Cbb).
\end{equation}
The two formulas are independent of the sign choice of $u$.
\end{lemma}

% dep-owner: SIM.v05.R1
\begin{proof}
The estimate $|\Tr B|\leq2\norm{B}$ and cyclicity of trace give
\begin{equation}
\label{eq:d-difference}
|d(v)-d(w)|
=\left|\frac{\Tr((v+w)(v-w))}{2}\right|
\leq(\norm{v}+\norm{w})\norm{v-w}.
\end{equation}
For nonzero complex numbers $z,t$, writing $r=|z|$ and $s=|t|$,
\[
|z-t|^2=(r-s)^2+rs\left|\frac{z}{r}-\frac{t}{s}\right|^2.
\]
Since the last absolute value is at most two, this identity implies
\[
\left|\frac{z}{|z|}-\frac{t}{|t|}\right|
\leq\frac{2|z-t|}{|z|+|t|}.
\]
Indeed, after squaring and using the identity, the required inequality
reduces to
\[
(r-s)^2\left|\frac{z}{r}-\frac{t}{s}\right|^2
\leq4(r-s)^2.
\]
For nonzero $v,w$ put $a=\norm{v}$ and $b=\norm{w}$. Split the
difference of the two phase multiples so that the phase difference
is multiplied by the smaller matrix norm. Then
\[
\norm{\mathcal F(v)-\mathcal F(w)}
\leq\left(1+\frac{2\min(a,b)(a+b)}{|d(v)|+|d(w)|}\right)\norm{v-w}.
\]
The denominator is at least $\frac{a^2+b^2}{K^2}$, and
$\min(a,b)(a+b)\leq a^2+b^2$. This proves the first estimate.
If one argument is zero, $\norm{\mathcal F(v)}=\norm{v}$ proves it.

We record the polar estimate needed for the second assertion.
Let $A=UP$ and $B=VQ$ be invertible matrices with $U,V$ unitary
and $P,Q>0$. Set $E=A-B$ and $W=U^*V$. Direct multiplication gives
\[
P(\I-W)+(\I-W)Q=U^*E-E^*V.
\]
For $P,Q>0$, the solution of $PX+XQ=C$ is
\[
X=\int_0^\infty e^{-tP}Ce^{-tQ}\,dt.
\]
Differentiate the integrand and integrate; the boundary at infinity
vanishes exponentially and its value at zero is $C$. Uniqueness
follows by diagonalizing $P$ and $Q$ separately: each coefficient of
a homogeneous solution is multiplied by a positive number $p_i+q_j$.
The same diagonalizations show that
$\norm{e^{-tP}}=e^{-t\lambda_{\min}(P)}$. Consequently
\begin{equation}
\label{eq:polar-factor-bound}
\norm{U-V}\leq
\frac{2\norm{A-B}}{\sigma_{\min}(A)+\sigma_{\min}(B)}.
\end{equation}
For $v\in\mathcal C_K\setminus\{0\}$ the two singular values have
product $|\det v|=\rho(v)^2$. Hence
\[
\sigma_{\min}(v)=\frac{\rho(v)^2}{\norm{v}}
\geq\frac{\rho(v)}{K}.
\]
Equation~\eqref{eq:d-difference} also gives
\[
|\rho(v)-\rho(w)|
\leq\frac{|d(v)-d(w)|}{\rho(v)+\rho(w)}
\leq K\norm{v-w}.
\]
Splitting the difference of the radius times polar factor, with the
smaller radius multiplying the polar difference, now gives
\[
\norm{\mathcal T(v)-\mathcal T(w)}
\leq\left(K+
\frac{2K\min(\rho(v),\rho(w))}{\rho(v)+\rho(w)}\right)\norm{v-w}
\leq2K\norm{v-w}.
\]
At zero, $\norm{\mathcal T(v)}=\rho(v)\leq\norm{v}$, since the
product of the singular values is at most the square of the larger.

For later smoothness statements, all finite positive matrix square
roots can be written explicitly as
\begin{equation}
\label{eq:positive-root-M2}
P^{\frac{1}{2}}=
\frac{P+\sqrt{\det P}\,\I_2}
     {\sqrt{\Tr P+2\sqrt{\det P}}}\qquad(P>0,\ P\in\M_2).
\end{equation}
Cayley--Hamilton verifies that its square is $P$; the numerator and
denominator show positivity. Unitary diagonalization gives uniqueness
of the positive square root. This formula and inversion show that
$v\mapsto Q_v$ is real smooth on the invertible matrices.

Finally, with $q=\I_2-p$ and $k=p^*p+q^*q$, we have
$k=\frac{\I_2+u^*u}{2}$ and $\det(u^*u)=1$. Cayley--Hamilton gives
\[
(\I_2+u^*u)^2=(\Tr(u^*u)+2)u^*u,
\qquad
h=\frac{\I_2+u^*u}{\sqrt{\Tr(u^*u)+2}}=|u|.
\]
Here determinant normalization of $k$, or of its trace normalization,
gives the same $h$. The identity
$(\I_2+u^*u)u=u^*(\I_2+u^*u)$ gives $hu=u^*h$.
Put $Q=u h^{-1}$. This is unitary, being the polar factor of $u$,
and $hu=u^*h$ implies $Q^*=Q$. From $u=Qh$ and $u^2=\I_2$ we get
$QhQ=h^{-1}$, and uniqueness of the positive square root gives
$Qh^{\frac{1}{2}}Q=h^{-\frac{1}{2}}$. Thus
$h^{\frac{1}{2}}u h^{-\frac{1}{2}}=Q$.
For $v=\epsi u\ne0$ we have $d(v)=\epsi^2$,
$\rho(v)=|\epsi|$ and
$Q_v=\frac{\epsi}{|\epsi|}Q$. These identities give
\eqref{eq:canonical-cone-identities}; the zero case is immediate.
The maps are nonlinear on the whole cone but restrict to an
antilinear and a linear map, respectively, on each fixed line
$\Cbb u$, as required by the transported adjoint and similarity.
\end{proof}

For a function on a metric space, write
$[f]_\alpha=\sup_{x\ne y}\frac{\norm{f(x)-f(y)}}{d(x,y)^\alpha}$,
with the supremum of an empty set assigned the value zero.

\begin{thm}
\label{thm:holder-collapse}
Let $X$ be a compact metric space and let $A\subset\C(X,\M_2)$ be
a norm-closed unital algebra containing $\C(X)\I_2$. Suppose that
every fibre is scalar or two-dimensional semisimple and that its
primitive involutions have norm at most $K$, where $K \geq 1$. Use the canonical
metric $h$ of \eqref{eq:g-h-fibre} on two-dimensional fibres and
put $h=\I_2$ on scalar fibres. Define
$J(a)=h^{-1}a^*h$ and $\Theta(a)=h^{\frac{1}{2}}a h^{-\frac{1}{2}}$.
For $a\in A$, put $\lambda_a=\frac{\Tr(a)}{2}$ and
$v_a=a-\lambda_a\I_2$. Then
\begin{equation}
\label{eq:canonical-section-maps}
J(a)=\overline{\lambda_a}\I_2+\mathcal F(v_a),\qquad
\Theta(a)=\lambda_a\I_2+\mathcal T(v_a).
\end{equation}
For every $0<\alpha\leq1$, an $\alpha$-H\"older section satisfies
\begin{align}
[J(a)]_\alpha
&\leq[\lambda_a]_\alpha+(1+2K^2)[v_a]_\alpha
\leq(3+4K^2)[a]_\alpha,\label{eq:holder-J}\\
[\Theta(a)]_\alpha
&\leq[\lambda_a]_\alpha+2K[v_a]_\alpha
\leq(1+4K)[a]_\alpha.\label{eq:holder-Theta}
\end{align}
Moreover $J(a)\in A$. The field $\Theta(a)$ belongs to the
selfadjoint image algebra $\Theta(A)$; it need not belong to $A$
and need not itself be selfadjoint. The constants are uniform as
the eigenvalue gap vanishes; their numerical optimality is not asserted.
\end{thm}

% dep-owner: SIM.v05.R4
\begin{proof}
On a two-dimensional fibre $v_a(x)=\epsi_xu_x$, and on a
scalar fibre it is zero. Thus $v_a(x)\in\mathcal C_K$ everywhere.
Lemma~\ref{reg:canonical} gives \eqref{eq:canonical-section-maps}.
Apply \eqref{eq:cone-Lipschitz} at each pair of points. The trace
estimate gives $[\lambda_a]_\alpha\leq[a]_\alpha$ and
$[v_a]_\alpha\leq2[a]_\alpha$, proving the displayed bounds,
including the Lipschitz endpoint. The same formulas show continuity
for every continuous section, whether or not $h$ has a limit at a
scalar fibre.

For membership, $J(a)(x)\in A_x$ by the fibre formula. Since $J(a)$
is continuous, Lemma~\ref{lem:localization} puts it in $A$.
This application can also be verified with explicit metric weights:
given a finite cover $U_1,\ldots,U_N$ on which chosen sections give
the required local errors, put $t_i(x)=\operatorname{dist}(x,X\setminus U_i)$,
taking $t_i=1$ if $U_i=X$, and set
$\varphi_i=\frac{t_i}{\sum_jt_j}$. The denominator is positive,
the weights sum to one, and $\varphi_i(x)>0$ implies $x\in U_i$.
The weighted sum of the chosen sections approximates $J(a)$ uniformly.
Closedness gives the same conclusion. Applying $\Theta$ to $J(a)$
gives $\Theta(a)^*$, so the image algebra is selfadjoint.
No full matrix fibre is present: on such a fibre a traceless section
can be a nonzero nilpotent and fail the cone condition.
\end{proof}

\begin{prop}
\label{prop:first-jet}
Let $v$ be differentiable on a neighbourhood of $0$ in $\R^n$, with
values in $\mathcal C_K$, and suppose that $v(0)=0$. Put $L=Dv(0)$
and let $G$ denote either $\mathcal F$ or $\mathcal T$.
Then $G\circ v$ is differentiable at zero if and only if
$x\mapsto G(Lx)$ is real linear. In this case its derivative is
exactly this real-linear map. In particular, $L=0$ implies a zero
derivative for $G\circ v$ at zero.
\end{prop}

% dep-owner: SIM.v05.R5
\begin{proof}
The cone is closed and is stable under real scalar multiplication.
Consequently,
\[
Lx=\lim_{t\to0+}\frac{v(tx)}{t} \in \mathcal C_K.
\]
Both maps $G$ are homogeneous for real scalars, including negative
scalars, and are Lipschitz on the cone. If $G\circ v$ has derivative
$B$, then
\[
Bx=\lim_{t\to0+}\frac{G(v(tx))}{t}=G(Lx),
\]
so $G\circ L$ is real linear. Conversely, if $G(Lx)=Bx$ for a
real-linear map $B$, then
\[
\norm{G(v(x))-Bx}
\leq\operatorname{Lip}(G|_{\mathcal C_K})\norm{v(x)-Lx}
=o(\norm{x}),
\]
which proves differentiability. This is a criterion at one point;
it does not assert continuity of the derivative on a neighbourhood.
In manifold charts it is invariant under coordinate changes by
the ordinary chain rule.
\end{proof}

\begin{prop}
\label{prop:factorization}
In the scalar/two-dimensional setting and with the canonical metric
of Theorem~\ref{thm:holder-collapse}, let $U$ be a coordinate
neighbourhood. Suppose that $m\geq1$, that $\lambda_a$ is $C^m$,
and that the traceless part factors as
\[
v_a=g w\quad\hbox{on }U,
\]
where $g$ is a complex-valued $C^m$ function, $w$ is a traceless
$\M_2$-valued $C^m$ function and $d(w)$ never vanishes on $U$.
Then $J(a)$ and $\Theta(a)$ are $C^m$ on $U$, including at the
zeros of $g$. On a relatively compact subneighbourhood on which
$|d(w)|$ has a positive lower bound, their derivative bounds are
controlled by that lower bound and the $C^m$ norms of $g,w,\lambda_a$,
without a negative power of $|g|$.
\end{prop}

% dep-owner: SIM.v05.R6
\begin{proof}
In this proof we extend the formulas defining $\mathcal F$ and $\mathcal T$ to the open set $\{w \in V:d(w) \ne 0\}$, without requiring the cone bound on $w$. For every complex scalar $t$ the explicit formulas give
$\mathcal F(tw)=\overline t\mathcal F(w)$ and
$\mathcal T(tw)=t\mathcal T(w)$, including $t=0$.
Both maps are real smooth on the open set $d\ne0$: for $\mathcal F$
this follows from its scalar formula, and for $\mathcal T$ from
\eqref{eq:positive-root-M2}, inversion and the positive scalar
functions $|d|$ and $\sqrt{|d|}$. Therefore
\[
J(a)=\overline{\lambda_a}\I_2+\overline g\,\mathcal F(w),
\qquad
\Theta(a)=\lambda_a\I_2+g\,\mathcal T(w)
\]
are $C^m$. On the indicated subneighbourhood, differentiating these
formulas proves the asserted bounds. No division by $g$ occurs.
This is a sufficient factorization hypothesis, not a necessary
factorization theorem for arbitrary sections.
\end{proof}

\begin{prop}
\label{prop:weighted-holder}
Let $(X,d)$ be a compact metric space, $0<\alpha\leq1$, and let
$a=\lambda\I_2+b$, with $\lambda$ and $b$ individually
$\alpha$-H\"older. Let $s\co X\to\operatorname{GL}_2(\Cbb)$ be a
field, not assumed continuous, with $\norm{s(x)}\leq M$ and
$\norm{s(x)^{-1}}\leq N$. Define
\[
\mathcal W_\alpha(s,b)
=\sup_{x\ne y}
\frac{\min(\norm{b(x)},\norm{b(y)})\norm{s(x)-s(y)}}{d(x,y)^\alpha}.
\]
If this quantity is finite, then $\Phi_s(a)=sas^{-1}$ is
$\alpha$-H\"older and
\begin{equation}
\label{eq:weighted-frame-bound}
[\Phi_s(a)]_\alpha
\leq[\lambda]_\alpha+MN[b]_\alpha
+N(1+MN)\mathcal W_\alpha(s,b).
\end{equation}
If $h$ is positive with $K^{-1}\I_2\leq h\leq K\I_2$, then
$J_h(a)=h^{-1}a^*h$ instead satisfies
\begin{equation}
\label{eq:weighted-adjoint-bound}
[J_h(a)]_\alpha
\leq[\lambda]_\alpha+K^2[b]_\alpha
+K(1+K^2)\mathcal W_\alpha(h,b).
\end{equation}
For $\Theta$ one may apply \eqref{eq:weighted-frame-bound} with
$s=h^{\frac{1}{2}}$, provided its stated weighted oscillation is finite.
These are regularity statements for fields; preservation of an algebra
is a separate algebraic condition.
\end{prop}

% dep-owner: SIM.v05.W1
\begin{proof}
Put $\delta_s=s(x)-s(y)$. The inverse identity is
\[
s(x)^{-1}-s(y)^{-1}=-s(x)^{-1}\delta_s s(y)^{-1}.
\]
In the difference of the transforms of $b$, first replace $b(x)$ by
$b(y)$ in the $x$ frame, at cost at most $MN\norm{b(x)-b(y)}$.
The remaining difference is
\[
\delta_s b(y)s(x)^{-1}
+s(y)b(y)(s(x)^{-1}-s(y)^{-1}),
\]
whose norm is at most $(N+MN^2)\norm{b(y)}\norm{\delta_s}$.
Interchanging $x,y$ gives the same bound with $\norm{b(x)}$.
Taking the smaller bound and adding the unchanged scalar part proves
\eqref{eq:weighted-frame-bound}. The sup norm is bounded by
$\norm{\lambda}_\infty+MN\norm{b}_\infty$.

For the adjoint first replace $b(x)^*$ by $b(y)^*$ in a fixed
frame, at cost $K^2\norm{b(x)-b(y)}$. The remaining two terms are
\[
(h(x)^{-1}-h(y)^{-1})b(y)^*h(x)
+h(y)^{-1}b(y)^*(h(x)-h(y)).
\]
The inverse identity bounds their sum by
$(K^3+K)\norm{b(y)}\norm{h(x)-h(y)}$. Reverse the two points,
choose the smaller amplitude, and use that conjugating $\lambda$
does not change its H\"older seminorm. This proves
\eqref{eq:weighted-adjoint-bound} without a comparison theorem for
operator square roots. No zero value of $b$ requires division.
\end{proof}

\begin{prop}
\label{prop:weighted-C1}
Let $\Omega\subset\R^m$ be open, let $Z\subset\Omega$ be relatively
closed, and write $a=\lambda\I_2+b$, where $\lambda$ and $b$ are
individually $C^1$. Suppose that $b(z)=0$ and $Db(z)=0$ for every
$z\in Z$. Let $s\co\Omega\setminus Z\to\operatorname{GL}_2(\Cbb)$
be $C^1$, with fixed bounds $\norm{s}\leq M$ and $\norm{s^{-1}}\leq N$.
Assume locally at each $z\in Z$ that
\[
\norm{b(x)}\norm{Ds(x)}\longrightarrow0
\quad\hbox{as }x\longrightarrow z\hbox{ through }\Omega\setminus Z.
\]
Extend $\Phi_s(a)$ to $Z$ by $\Phi_s(a)(z)=\lambda(z)\I_2$.
This extension is $C^1$, with derivative $D\lambda(z)\I_2$ on $Z$.
\end{prop}

% dep-owner: SIM.v05.W3
\begin{proof}
At $z\in Z$, differentiability of $b$ with zero derivative gives
$b(x)=o(|x-z|)$. The bound $\norm{sbs^{-1}}\leq MN\norm{b}$
proves differentiability of the extended nonscalar part at $z$,
with derivative zero. Off $Z$, for a direction $e$ put
$q_e=(D_e s)s^{-1}$. Product differentiation and the inverse identity give
\[
D_e(sbs^{-1})=s(D_e b)s^{-1}+[q_e,sbs^{-1}],
\]
and hence
\[
\norm{D(sbs^{-1})}
\leq MN\norm{Db}+2MN^2\norm{b}\norm{Ds}.
\]
Both terms tend to zero at $z$. At points of $Z$ the derivative is
already zero, so the derivative of the extended nonscalar part is
continuous there. It is continuous off $Z$ by the hypotheses.
Adding the scalar term proves the claim. If $Z=\Omega$ the field
is just $\lambda\I_2$; if $Z$ is empty the product rule applies.
The assertion is local and therefore holds in smooth manifold charts.
It is a sufficient criterion with a vanishing first jet, not merely
vanishing values.
\end{proof}

The next example shows why the first-jet condition is substantive.
The obstruction concerns the image algebra itself being selfadjoint.
Containment in a larger selfadjoint algebra would give no such conclusion.

\begin{example}\normalfont\label{ex:C1-obstruction}
There is a separable amenable commutative algebra
$\C(S^2)\I_2\subset A\subset\C(S^2,\M_2)$, with only scalar and
two-dimensional semisimple fibres and $\mathrm K(A)\leq\sqrt{10}$,
and a smooth section $v\in A$, with the following properties.
Its canonical transported adjoint is not differentiable at a scalar
fibre. In fact, for every field of invertible matrices $S$ for which
$\Theta_S(A)=\{SaS^{-1}:a\in A\}$ is a selfadjoint subalgebra of
$\C(S^2,\M_2)$, neither $J_S(v)=S^{-1}\Theta_S(v)^*S$ nor
$\Theta_S(v)$ is differentiable there.
\end{example}

% dep-owner: SIM.v05.E1.A
\begin{proof}
On the unit sphere in $\R^3$, with coordinates $(x,y,z)$, let $Z$
be the two poles and put
\[
v(x,y,z)=\begin{bmatrix}x+iy&2y\\2y&-x-iy\end{bmatrix},\qquad
q(x,y)=x^2+3y^2+2ixy.
\]
Multiplication gives $v^2=q\I_2$ and $\Tr v=0$, while
\[
|q|\geq x^2+3y^2\geq x^2+y^2,\qquad
\norm{v}^2\leq\Tr(v^*v)=2x^2+10y^2\leq10(x^2+y^2).
\]
Thus $q$ vanishes precisely on $Z$ and has positive real part
elsewhere. Its principal square root $\epsi$ is continuous,
nonzero off $Z$, and extends by zero to $Z$. More explicitly, off $Z$,
\[
\epsi=
\sqrt{\frac{|q|+\operatorname{Re}q}{2}}
+i\frac{\operatorname{Im}q}
        {\sqrt{2(|q|+\operatorname{Re}q)}}.
\]
The field $u=\frac{v}{\epsi}$ off $Z$ satisfies $u^2=\I_2$
and $\norm{u}\leq\sqrt{10}$. Let $A$ consist of all continuous
matrix fields taking values in $\Cbb\I_2+\Cbb v(\xi)$ off $Z$
and scalar values at the poles. These pointwise conditions are closed
under the algebra operations and are intersections of closed evaluation
conditions. They define a norm-closed unital $\C(S^2)$-module algebra.
It is commutative, contains the smooth section $v$, and has exactly
the stated fibres, since $\I_2$ and $v$ realize their spans off $Z$.

We verify amenability independently of the global theorem. Set
\[
Y=\{(\xi,w)\in S^2\times\Cbb:w^2=q(\xi)\}.
\]
This is a compact metrizable space: it is closed and its second
coordinate is bounded. Over a pole the two sheets meet at $(\xi,0)$;
off the poles they are $w=\pm\epsi(\xi)$. For $a\in A$, put
$\lambda=\frac{\Tr a}{2}$, and write $a=\lambda\I_2+\mu v$ off $Z$.
There $\mu$ is continuous because
$\mu=\frac{\Tr(av)}{2q}$. Define
\[
\Phi(a)(\xi,w)=\lambda(\xi)+\mu(\xi)w
\quad(\xi\notin Z),\qquad
\Phi(a)(\xi,0)=\lambda(\xi)\quad(\xi\in Z).
\]
These are the eigenvalues of $a(\xi)$, so
$|\Phi(a)(\xi,w)|\leq\norm{a(\xi)}$. Moreover
$|\mu w|\leq\norm{a-\lambda\I_2}\longrightarrow0$ at a pole.
Thus $\Phi$ is a contractive unital homomorphism $A\to\C(Y)$.

Conversely, for $f\in\C(Y)$ put
\[
\lambda(\xi)=\frac{f(\xi,w)+f(\xi,-w)}{2},\qquad
\psi(\xi,w)=\frac{f(\xi,w)-f(\xi,-w)}{2}.
\]
For $w\ne0$ define
$a(\xi)=\lambda(\xi)\I_2+\frac{\psi(\xi,w)v(\xi)}{w}$,
and at a pole set $a(\xi)=f(\xi,0)\I_2$. The expression is
independent of the sign of $w$. It is continuous away from the poles
by local square-root branches. At a pole $\psi$ tends to zero and
$\norm{\frac{v}{w}}\leq\sqrt{10}$, proving continuity there.
Equivalently, the continuous invariant expression on $Y$ descends
through its continuous compact-to-Hausdorff projection onto $S^2$.
Thus $a\in A$, $\Phi(a)=f$, and
\[
\norm{\Phi^{-1}(f)}\leq(1+\sqrt{10})\norm{f}.
\]
The bounded algebra isomorphism $A\cong\C(Y)$ proves separability.
By Lemma~\ref{lem:scalar-diagonal}, $\C(Y)$ has a contractive
approximate diagonal. Applying $\Phi^{-1}\ot\Phi^{-1}$ to it gives
a bounded approximate diagonal of $A$, proving amenability.

Off $Z$ the canonical metric is
\[
h=\frac{\I_2+u^*u}{\sqrt{\det(\I_2+u^*u)}}=|u|,
\]
and we set $h=\I_2$ at the poles. It is continuous off $Z$ and
uniformly bounded with uniformly bounded inverse, by the bound on
$u$. Conjugation by $h^{\frac{1}{2}}$ and its inverse preserves
continuity at the poles: subtract the scalar limiting value and
apply the uniform bounds. The relation $hu=u^*h$ selfadjointizes
each two-dimensional fibre. Conversely, pulling back the adjoint
of a transported section yields a continuous section with the
prescribed pointwise fibre values, hence belongs to $A$ by its
definition. Thus this field does have a selfadjoint image algebra.

For the displayed smooth section the canonical transported adjoint is
\[
J(v)=\frac{\overline\epsi}{\epsi}v
=\frac{\overline q}{|q|}v\quad\hbox{off }Z,
\qquad J(v)=0\quad\hbox{on }Z.
\]
Use the north-pole chart
$(x,y)\mapsto(x,y,\sqrt{1-x^2-y^2})$. The section $v$ is exactly
real linear in $x,y$. Along each coordinate axis $q$ is positive
real, so $J(v)=v$. Differentiability would therefore force its
derivative to be this real-linear map. Along $x=y=t>0$, however,
the multiplier is
$\frac{4-2i}{\sqrt{20}}=\frac{2-i}{\sqrt5}\ne1$.
The off-diagonal directional derivative would be
$\frac{2(2-i)}{\sqrt5}$ instead of $2$, a contradiction.

This transported-adjoint formula is independent of the particular
selfadjointizing field. Indeed $\Theta_S(A)$ is commutative and
selfadjoint, so $\Theta_S(v)(\xi)$ is normal, with eigenvalues
$\pm\epsi(\xi)$. Its adjoint is
$\frac{\overline\epsi}{\epsi}\Theta_S(v)(\xi)$.
Pulling this identity back gives exactly the same formula for $J_S(v)$.

Finally suppose that $b=\Theta_S(v)$ itself were differentiable
at the north pole. It is zero at that pole and $b^2=q\I_2$.
On the $x$-axis it is normal with real eigenvalues $\pm x$, and
on the $y$-axis it is normal with real eigenvalues $\pm\sqrt3 y$.
Thus it is selfadjoint on both axes. Its two partial derivatives
$P,Q$ would consequently be selfadjoint, as would $P+Q$. Along
$(t,t)$ differentiability and $b(t,t)^2=(4+2i)t^2\I_2$ would give
\[
(P+Q)^2=(4+2i)\I_2,
\]
which is impossible for a selfadjoint matrix. No uniform bound on
$S$ is required for this last contradiction once differentiability
is assumed. The square root $\epsi$ was globally defined off
the poles, so this obstruction is not caused by monodromy.
\end{proof}

The final example has a different quantifier. It exhibits a permitted
choice of extension over full matrix fibres with poor regularity;
it does not exclude a better choice of extension.

\begin{example}\normalfont\label{ex:bad-extension}
There is a compact metric base and an amenable central algebra with
$\mathrm K(A)=2$, together with a metric extension satisfying the
exact ball constraint in the construction of the main theorem, for
which a Lipschitz section has both transported images non-H\"older
of every positive exponent. Another admissible extension preserves
the regularity of this section.
\end{example}

% dep-owner: SIM.v05.E2.A
\begin{proof}
Put $x_n=\frac{1}{\log(n+1)}$ and give
\[
X=\{0\}\cup\{x_n:n\geq1\}\cup\{2\}\subset\R
\]
the inherited metric. Let
\[
p=\begin{bmatrix}1&\frac{3}{4}\\0&0\end{bmatrix},\qquad
B_p=\Cbb p+\Cbb(\I_2-p).
\]
Let $A$ be all continuous sections scalar at $0$, arbitrary in
$\M_2$ at the points $x_n$, and taking values in $B_p$ at $2$.
These are closed unital $\C(X)$-module conditions. Its strata are
$Z=\{0\}$, $F=\{2\}$ and the full matrix sequence points. For
$u=2p-\I_2$, the positive matrix $u^*u$ has trace $\frac{17}{4}$
and determinant one, hence eigenvalues $4$ and $\frac{1}{4}$.
Therefore $\norm{u}=2$ and $\mathrm K(A)=2$.

Here is an independent amenability argument. Let $D_N$ be the
subalgebra constant scalar on $0$ and the tail $x_n$, $n>N$.
Then
\[
D_N\cong\M_2^N\oplus_\infty\Cbb\oplus_\infty B_p
\]
isometrically, and these algebras increase with dense union in $A$.
One fixed invertible matrix diagonalizes $p$, so $D_N$ is isomorphic
to $E_N=\M_2^N\oplus_\infty\Cbb\oplus_\infty\Cbb^2$ with
isomorphism and inverse norms bounded independently of $N$.
The latter algebra is linearly spanned by a finite unitary group:
take the sixteen-element Pauli group on each matrix coordinate
and independent signs on each scalar coordinate. To see that the
span includes the separate coordinates, subtract two tuples which
differ only in that coordinate by multiplication by $-1$; the
Pauli matrices span its matrix coordinate and $1$ spans a scalar
coordinate. For any finite unitary group $G$ spanning an algebra,
\[
d_G=\frac{1}{|G|}\sum_{g\in G}g\ot g^{-1}
\]
has projective norm at most one and product one. For $h\in G$,
reindex $k=hg$ in the left action; its terms become
$k\ot k^{-1}h$, which are the right-action terms. The tensor is
therefore central for $G$ and its linear span. Transport these
diagonals to $D_N$ to obtain diagonals $m_N$ with a uniform bound.
For $a\in A$, choose $a_N\in D_N$ with
$\norm{a-a_N}\to0$. Then
$\norm{a\cdot m_N-m_N\cdot a}_\pi
\leq2\norm{a-a_N}\norm{m_N}_\pi\to0$, and the products are one.
Thus $A$ has a bounded approximate diagonal.

At $2$ the canonical determinant-normalized metric is
\[
h_2=\begin{bmatrix}\frac{4}{5}&\frac{3}{5}\\
                       \frac{3}{5}&\frac{17}{10}\end{bmatrix}.
\]
It has determinant one and eigenvalues $2,\frac{1}{2}$.
Choose $h(x_n)=\operatorname{diag}(2,\frac{1}{2})$ for even $n$
and $h(x_n)=\operatorname{diag}(\frac{1}{2},2)$ for odd $n$,
and set $h(0)=\I_2$. On $U=X\setminus Z$, its trace normalization
$g=\frac{4}{5}h$ has trace two and
$\norm{g-\I_2}=\frac{3}{5}$. At $2$ it is the prescribed
trace-normalized canonical metric. Since $U$ is discrete,
$g-\I_2$ is a continuous extension of this value into precisely
the ball $\mathcal V_r$ used in the main construction, with
$r=\frac{K^2-1}{K^2+1}=\frac{3}{5}$. Determinant normalization
recovers $h$. Thus the extension has the exact permitted bound
$K=2$. This asserts the properties required in the construction;
it does not assert that a specified convex-hull-preserving
Dugundji operator, applied to a singleton $F$, would choose it.

The section $a(t)=t(2-t)E_{12}$ restricted to $X$ belongs to $A$
and is Lipschitz, being the restriction of a polynomial on $[0,2]$.
It vanishes at $0$ and $2$. Write $a_n=x_n(2-x_n)$. Direct conjugation gives
\[
J(a)(x_n)=
\begin{cases}4a_nE_{21}&n\ \text{even},\\
\frac{1}{4}a_nE_{21}&n\ \text{odd},\end{cases}
\qquad
\Theta(a)(x_n)=
\begin{cases}2a_nE_{12}&n\ \text{even},\\
\frac{1}{2}a_nE_{12}&n\ \text{odd}.\end{cases}
\]
Both images are continuous at zero because $a_n\to0$. For large
even $n$, $x_n<1$, $a_n\geq x_n$ and $a_{n+1}<a_n$.
Their adjacent differences are at least $\frac{15}{4}x_n$ for $J$
and $\frac{3}{2}x_n$ for $\Theta$. On the other hand,
\[
0<x_n-x_{n+1}
=\frac{\log\left(\frac{n+2}{n+1}\right)}
       {\log(n+1)\log(n+2)}
\leq\frac{1}{(n+1)\log^2(n+1)}.
\]
For every fixed $\alpha>0$, the H\"older quotients are therefore
bounded below by a positive constant times
$(n+1)^\alpha\log(n+1)^{2\alpha-1}$, which tends to infinity.
Neither image is H\"older of any positive exponent.

In contrast, keeping the same canonical $h_2$ and taking
$h(x_n)=\I_2$ at all sequence points gives another permitted
extension, which preserves this section's regularity. The point $2$
is isolated and both the original and transported sections vanish
there. This example therefore concerns the failure of arbitrary
extension choices, whereas Example~\ref{ex:C1-obstruction} excludes
every selfadjointizing field for its differentiability assertion.
\end{proof}

The weighted hypotheses compare nearby pairs of points, or derivatives
of the frame. A bound on $\norm{b(x)}$ only in terms of
$\operatorname{dist}(x,Z)$ controls approach to $Z$ but does not
bound the oscillation between nearby points outside $Z$.
The pure scalar/two-dimensional case has the additional automatic
cancellation in \eqref{eq:cone-maps}. These results leave open the
existence of regularity-adapted extensions on arbitrary mixed strata,
the optimal constants and more general higher-order compatibility
conditions.

\paragraph{AI statement.}
The author acknowledges the use of AI tools for language polishing, exploratory mathematical discussions and feedback during the development and preparation of this manuscript.

\paragraph{Competing interests} The author declares that he has no competing interests.

\paragraph{Data availability} No data sets were generated during this study.

{\footnotesize
\vspace{0.2cm}
\noindent C\'edric Arhancet\\
\noindent 6 rue Didier Daurat, 81000 Albi, France\\
URL: \href{https://sites.google.com/site/cedricarhancet}{https://sites.google.com/site/cedricarhancet}\\
cedric.arhancet@protonmail.com\\
ORCID: 0000-0002-5179-6972
}

\small
\begin{thebibliography}{CSS+12}

\bibitem[BLM04]{BLM04}
D. P. Blecher and C. Le Merdy.
\newblock Operator algebras and their modules---an operator space approach.
\newblock London Mathematical Society Monographs. New Series, 30. The Clarendon Press, Oxford University Press, Oxford, 2004.

\bibitem[BL24]{BL24}%
C. B\"onicke and K. Li.
\newblock Nuclear dimension of subhomogeneous twisted groupoid $C^*$-algebras and dynamic asymptotic dimension.
\newblock Int. Math. Res. Not. IMRN 2024 (2024), no. 16, 11597--11610.
\newblock \url{https://doi.org/10.1093/imrn/rnae133}.

\bibitem[BO08]{BO08}
N. P. Brown and N. Ozawa.
\newblock $C^*$-algebras and finite-dimensional approximations.
\newblock Graduate Studies in Mathematics, 88. American Mathematical Society, Providence, RI, 2008.

\bibitem[Cho13]{Cho13}
Y. Choi.
\newblock On commutative, operator amenable subalgebras of finite von Neumann algebras.
\newblock J. Reine Angew. Math. 678 (2013), 201--222.

\bibitem[CFO14]{CFO14}
Y. Choi, I. Farah and N. Ozawa.
\newblock A nonseparable amenable operator algebra which is not isomorphic to a $C^*$-algebra.
\newblock Forum Math. Sigma 2 (2014), e2, 12 pp.

\bibitem[CSS+12]{CSS+12}%
E. Christensen, A. M. Sinclair, R. R. Smith, S. A. White and W. Winter.
\newblock Perturbations of nuclear $C^*$-algebras.
\newblock Acta Math. 208 (2012), no. 1, 93--150.
\newblock \url{https://doi.org/10.1007/s11511-012-0075-5}.

\bibitem[CM19]{CM19}
R. Clou\^atre and L. W. Marcoux.
\newblock Residual finite dimensionality and representations of amenable operator algebras.
\newblock J. Math. Anal. Appl. 472 (2019), no. 2, 1346--1368.

\bibitem[Dug51]{Dug51}
J. Dugundji.
\newblock An extension of Tietze's theorem.
\newblock Pacific J. Math. 1 (1951), no. 3, 353--367.

\bibitem[Fol15]{Fol15}%
G. B. Folland.
\newblock {\em A course in abstract harmonic analysis}, second edition.
\newblock CRC Press, Boca Raton, 2015.

\bibitem[GZ15]{GZ15}%
R. Ghamarshoushtari and Y. Zhang.
\newblock Amenability properties of Banach algebra valued continuous functions.
\newblock J. Math. Anal. Appl. 422 (2015), no. 2, 1335--1341.
\newblock \url{https://doi.org/10.1016/j.jmaa.2014.09.042}.

\bibitem[Gif06]{Gif06}
J. A. Gifford.
\newblock Operator algebras with a reduction property.
\newblock J. Aust. Math. Soc. 80 (2006), no. 3, 297--315.

\bibitem[Haa83]{Haa83}
U. Haagerup.
\newblock All nuclear $C^*$-algebras are amenable.
\newblock Invent. Math. 74 (1983), no. 2, 305--319.

\bibitem[HW25]{HW25}%
A. an Huef and D. P. Williams.
\newblock Nuclear dimension of groupoid $C^*$-algebras with large abelian isotropy, with applications to $C^*$-algebras of directed graphs and twists.
\newblock Int. Math. Res. Not. IMRN (2025).
\newblock Author version: \url{https://arxiv.org/abs/2412.10241}.

\bibitem[Joh72]{Joh72}
B. E. Johnson.
\newblock Cohomology in Banach algebras.
\newblock Mem. Amer. Math. Soc. 127 (1972).

\bibitem[Joh88]{Joh88}%
B. E. Johnson.
\newblock Approximately multiplicative maps between Banach algebras.
\newblock J. London Math. Soc. (2) 37 (1988), no. 2, 294--316.
\newblock \url{https://doi.org/10.1112/jlms/s2-37.2.294}.

\bibitem[KK26]{KK26}%
T. Kania and J. K{\fontencoding{T1}\selectfont\char161}kol.
\newblock Amenability constants for unconditional sums of Banach algebras.
\newblock Math. Nachr. 299 (2026), no. 9, 2472--2494.
\newblock \url{https://doi.org/10.1002/mana.70201}.

\bibitem[MP16]{MP16}
L. W. Marcoux and A. I. Popov.
\newblock Abelian, amenable operator algebras are similar to $C^*$-algebras.
\newblock Duke Math. J. 165 (2016), no. 12, 2391--2406.

\bibitem[Meg98]{Meg98}%
R. E. Megginson.
\newblock {\em An introduction to Banach space theory}.
\newblock Graduate Texts in Mathematics \textbf{183}, Springer, New York, 1998.

\bibitem[Met14]{Met14}%
G. M\'etivier.
\newblock {\em L$^2$ well-posed Cauchy problems and symmetrizability of first order systems}.
\newblock J. \textit{\'Ecole polytechnique --- Math.} \textbf{1} (2014), 39--70. DOI: \href{https://doi.org/10.5802/jep.3}{10.5802/jep.3}.

\bibitem[Mic56]{Mic56}%
E. Michael.
\newblock Continuous selections. I.
\newblock Ann. of Math. (2) 63 (1956), no. 2, 361--382.
\newblock \url{https://doi.org/10.2307/1969615}.

\bibitem[MS18]{MS18}%
M. Miglioli and P. Schlicht.
\newblock Geometric aspects of similarity problems.
\newblock Int. Math. Res. Not. IMRN 2018 (2018), no. 23, 7171--7197.
\newblock \url{https://doi.org/10.1093/imrn/rnx102}.

\bibitem[PR25]{PR25}%
A. Parusi\'nski and A. Rainer.
\newblock {\em Perturbation theory of polynomials and linear operators}.
\newblock In {\em Handbook of Geometry and Topology of Singularities VII}, Springer, 2025, 121--202. DOI: \href{https://doi.org/10.1007/978-3-031-68711-2_3}{10.1007/978-3-031-68711-2\_3}.
\newblock Author version: \href{https://arxiv.org/abs/2308.01299}{arXiv:2308.01299}.

\bibitem[Phi07]{Phi07}%
N. C. Phillips.
\newblock Recursive subhomogeneous algebras.
\newblock Trans. Amer. Math. Soc. 359 (2007), no. 10, 4595--4623.
\newblock \url{https://doi.org/10.1090/S0002-9947-07-03850-0}.

\bibitem[Pis98]{Pis98}%
G. Pisier.
\newblock Joint similarity problems and the generation of operator algebras with bounded length.
\newblock Integral Equations Operator Theory 31 (1998), no. 3, 353--370.
\newblock \url{https://doi.org/10.1007/BF01195125}.

\bibitem[Pis99]{Pis99}%
G. Pisier.
\newblock The similarity degree of an operator algebra.
\newblock St. Petersburg Math. J. 10 (1999), no. 1, 103--146.
\newblock \url{https://arxiv.org/abs/math/9706211}.

\bibitem[Pis12]{Pis12}%
G. Pisier.
\newblock Grothendieck's theorem, past and present.
\newblock Bull. Amer. Math. Soc. (N.S.) 49 (2012), no. 2, 237--323.
\newblock \url{https://doi.org/10.1090/S0273-0979-2011-01348-9}.

\bibitem[Rai14]{Rai14}%
A. Rainer.
\newblock {\em Differentiable roots, eigenvalues, and eigenvectors}.
\newblock Israel J. Math. \textbf{201} (2014), 99--122. DOI: \href{https://doi.org/10.1007/s11856-014-0007-5}{10.1007/s11856-014-0007-5}.

\bibitem[RS60]{RS60}%
G.-C. Rota and G. Strang.
\newblock A note on the joint spectral radius.
\newblock Nederl. Akad. Wetensch. Proc. Ser. A 63 = Indag. Math. 22 (1960), 379--381.
\newblock \url{https://doi.org/10.1016/S1385-7258(60)50046-1}.

\bibitem[Roy11]{Roy11}%
J. Roydor.
\newblock Near inclusions of amenable operator algebras.
\newblock Bull. London Math. Soc. 43 (2011), no. 5, 965--971.
\newblock \url{https://doi.org/10.1112/blms/bdr033}.

\bibitem[Run02]{Run02}%
V. Runde.
\newblock {\em Lectures on amenability}.
\newblock Lecture Notes in Mathematics \textbf{1774}, Springer, Berlin, 2002.

\bibitem[Win04]{Win04}%
W. Winter.
\newblock Decomposition rank of subhomogeneous $C^*$-algebras.
\newblock Proc. London Math. Soc. (3) 89 (2004), no. 2, 427--456.
\newblock \url{https://doi.org/10.1112/S0024611504014716}.

\bibitem[WZ10]{WZ10}%
W. Winter and J. Zacharias.
\newblock The nuclear dimension of $C^*$-algebras.
\newblock Adv. Math. 224 (2010), no. 2, 461--498.
\newblock \url{https://doi.org/10.1016/j.aim.2009.12.005}.

\end{thebibliography}
\end{document}